\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{conjecture}[thm]{Conjecture}
\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Sound speeds in a Gross-Pitaevskii gas of sodium atoms}
\author{Codex 6.3 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study density and spin sound in a balanced Bose gas confined in one direction. For the coupled Gross-Pitaevskii equations the ratio of spin speed to density speed exceeds its homogeneous value at every finite positive density. In a harmonic trap we prove that the squared enhancement has sharp upper bound $6/5$ by showing that the transverse kinetic energy decreases strictly with density. We determine the leading asymptotics of the height and location of the maximum as the relative spin coupling tends to zero. For power traps the corresponding Thomas-Fermi moment ratio fails as a uniform bound when the walls are sufficiently steep. With sodium scattering lengths the computed maximum speed ratio in a harmonic trap is close to $0.20265$, compared with $0.18895$ in the homogeneous gas.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How fast does sound travel in a gas of sodium atoms? In the experiment of Kim, Hong and Shin~\cite{KHS} there are 2 answers. One can send a circular wave across the cloud by pushing the atoms out of the way. One can also push the atoms in one spin state outwards and attract the others towards the center. In the first case one sees a ring in the total density, and in the second one sees a much slower ring in the difference of the densities.

This is the third paper in our project on acoustic horizons. In~\cite{AL} we studied rubidium atoms moving along a line, and in~\cite{LA} we studied cesium atoms moving in a plane. In both cases we asked how the sound speed changes when we double the density. Here we can ask a simpler question. Does the ratio of the 2 speeds change at all?

The motivation comes from Hawking's prediction~\cite{H} of particle creation by black holes and Unruh's proposal~\cite{U} to study a moving fluid. In the rubidium experiments at the Technion, Lahav and collaborators~\cite{Lahav} created a sonic horizon and Steinhauer~\cite{S} studied phonon correlations across it. A mixture can flow faster than spin sound and slower than density sound. If $c_-<v<c_+$, only the density wave can travel upstream at long wavelengths. Berti and collaborators~\cite{B} studied radiation at a spin horizon. Here we compute the equilibrium speeds.

Write $c_+,c_-$ for the speeds of density and spin sound. Let $g$ be the interaction strength of atoms in the same state and $h$ that of atoms in different states. For equal populations and $0<h<g$ the homogeneous prediction is
\[
 \gamma_0=\sqrt r,\qquad r=\frac{g-h}{g+h}.
\]
The density cancels. It still cancels if we replace the density by the same average in both formulas. Why should a spin wave and a density wave perform the same averaging?

In a layer we can compute the 2 averages by solving a problem on a line. In suitable units the common transverse profile $u$ is the positive normalized ground state of
\[
 -\frac12 u''+\frac{|z|^p}{2}u+\lambda u^3=\mu u,\qquad
 \int_{\mathbb R}u^2=1.
\]
Here $p>0$ and $\lambda>0$ is proportional to the total number of atoms per unit area. We use the long wavelength speeds of the coupled Gross-Pitaevskii equations, with no coherent transfer between the states. Put
\[
 \gamma=\frac{c_-}{c_+},\qquad Q_p(\lambda,r)=\frac{\gamma^2}{r},\qquad
 T_p(\lambda)=\frac12\int_{\mathbb R}|u'|^2.
\]
In derivatives of $T_p$ and $\mu$ the variable is $\lambda$. Our first result relates the sound problem for a mixture to the kinetic energy of a single condensate.

\begin{introthm}
For $p,\lambda>0$ the squared enhancement $Q_p(\lambda,r)$ decreases strictly and is strictly convex in $0<r<1$. We have $\sqrt r<\gamma<1$ and
\[
 \sup_{0<r<1}Q_p(\lambda,r)
 =\frac{\int_{\mathbb R}u^4}{\mu'(\lambda)}
 =\frac{2(p+1)}{2p+1}+\frac{2(p+2)}{2p+1}\frac{T_p'(\lambda)}{\mu'(\lambda)}
\]
for the balanced mixture in the transverse potential $|z|^p/2$.
\end{introthm}

Write $C_p=2(p+1)/(2p+1)$. For a harmonic trap we have $C_2=6/5$. This number comes from the parabola $1-x^2$ on $[-1,1]$. Its mean is $2/3$, its mean square is $8/15$ and $(8/15)/(2/3)^2=6/5$. To see this factor in the sound speeds we must specify which parameter varies first.

\begin{introthm}
For every $p>0$ the squared enhancement in the balanced mixture satisfies
\[
 \lim_{r\downarrow0}\lim_{\lambda\to\infty}Q_p(\lambda,r)=1,\qquad
 \lim_{\lambda\to\infty}\lim_{r\downarrow0}Q_p(\lambda,r)=C_p.
\]
At fixed $0<r<1$ the maximum over $\lambda>0$ is attained. This maximum decreases strictly with $r$, from $\sup_{\lambda>0}\int u^4/\mu'(\lambda)$ to $1$.
\end{introthm}

What happens between these extremes? In a layer of large density the transverse radius is proportional to $\lambda^{1/(p+1)}$. The spin wave must choose between following the density profile and changing shape across this growing interval. The balance is governed by
\[
 r\lambda^{(p+2)/(p+1)}.
\]
If we keep this product fixed, the limiting squared enhancement is given by a quadratic minimization on $(-1,1)$. Varying the product gives every intermediate value between $1$ and $C_p$.

Does the number $6/5$ coming from a parabola bound the answer even for a cloud whose profile is close to a Gaussian? Theorem A reduces this question to the sign of a derivative. We obtain a strict inequality at every finite density.

\begin{introthm}
In harmonic confinement $T_2'(\lambda)<0$ and
\[
 1<Q_2(\lambda,r)<\frac{\int u^4}{\mu'(\lambda)}<\frac65
\]
for every $\lambda>0$ and $0<r<1$. The constant $6/5$ is sharp. Any maximizing density $\lambda_r$ of $Q_2(\cdot,r)$ satisfies
\[
 \lambda_r\sim\frac23\left(\frac{175\log(1/r)}{8r}\right)^{3/8}
\]
as the coupling ratio $r$ tends to zero.
\end{introthm}

We are thus led to ask whether every power trap has the same property with its own moment ratio $C_p$. In a steep trap the walls can prevent the cloud from expanding appreciably.

\begin{introthm}
Fix $\lambda>0$ and $0<r<1$. For all sufficiently large $p$ we have
\[
 Q_p(\lambda,r)>C_p.
\]
Moreover, for every sufficiently large finite $p$, the transverse kinetic energy has a strict local minimum followed by a strict local maximum as the density increases.
\end{introthm}

Our computations suggest a first contact with $C_p$ near $p=7.0018$ when we allow all coupling ratios, and near $p=8.9478$ for the central sodium scattering lengths of Kim, Hong and Shin~\cite{KHS}. The existence of sharp thresholds and the uniqueness of the maximum in a harmonic trap are open questions in this work.

The paper is organized as follows. Sections 1 and 2 introduce the mixture and its sound modes. Sections 3 and 4 give the sharp bound at fixed density and its low density expansion. Sections 5 and 6 study the large density limits. Sections 7 and 8 establish the harmonic bound and locate the maximum for small spin coupling. Section 9 deals with steep traps. Sections 10 and 11 return to sodium and to the critical exponents.

\medskip
\noindent {\em Acknowledgements}. We thank Claude for careful readings, for independent symbolic and Fourier checks, for suggesting a closer comparison with the sodium experiment and for pointing out the work of Gallo on the kinetic energy.

\section{A balanced mixture}

The sodium experiment uses 2 internal states of the same atom. The masses are equal, and interchanging the states leaves the interaction energy unchanged. If $n_1,n_2$ are the 3-dimensional number densities, this energy per unit volume is
\[
 \frac g2(n_1^2+n_2^2)+h n_1n_2
 =\frac{g+h}{4}(n_1+n_2)^2+\frac{g-h}{4}(n_1-n_2)^2.
\]
One sees immediately why a spin wave can be slow. For $h$ close to $g$, changing the composition at fixed total density costs very little energy.

In a uniform sample of total density $n$ and atomic mass $m$, the linearized continuity and force equations give
\[
 \partial_t^2\binom{\delta n_1}{\delta n_2}
 =\frac{n}{2m}
 \begin{pmatrix}g&h\\ h&g\end{pmatrix}
 \Delta\binom{\delta n_1}{\delta n_2}
\]
to leading order in the wave number. The eigenvectors $(1,1)$ and $(1,-1)$ give the density and spin waves. Thus $c_\pm^2=n(g\pm h)/(2m)$, and $\gamma_0^2=r$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x/\sgn/\lab in {0/1/Density wave,7.25/-1/Spin wave}{
 \begin{scope}[shift={(\x,0)}]
  \node at (3,1.05) {\lab};
  \foreach \y/\sign/\col/\name in {0.32/1/blue!75!black/1,-0.73/\sgn/magenta!80!black/2}{
   \draw[gray!65,->] (0,\y)--(6.1,\y);
   \draw[very thick,\col,domain=0:6,samples=90] plot (\x,{\y+0.33*\sign*sin(120*\x)});
   \node[left,\col] at (0,\y) {$\delta n_{\name}$};
  }
 \end{scope}
}
\end{tikzpicture}

\small Density changes in the 2 components at a fixed time.
\end{center}

We now confine the atoms in one direction. For a common external potential $V_{\rm phys}$ depending on the perpendicular coordinate $Z$, the equations of Gross~\cite{G} and Pitaevskii~\cite{P} take the coupled form
\[
 i\hbar\partial_t\Psi_j=
 \left(-\frac{\hbar^2}{2m}\Delta+V_{\rm phys}(Z)
       +g|\Psi_j|^2+h|\Psi_{3-j}|^2\right)\Psi_j,\qquad j=1,2.
\]
We work at zero temperature with $0<h<g$. We neglect spin exchange, coherent coupling and interactions beyond the contact terms displayed here. The planar directions are translation invariant. This is a local model for a wide, oblate cloud.

Choose a unit of length $l$ and the corresponding energy $E_l=\hbar^2/(ml^2)$ so that $V_{\rm phys}(lz)=E_l|z|^p/2$. For harmonic confinement $l=\sqrt{\hbar/(m\omega_z)}$ and $E_l=\hbar\omega_z$. If $\sigma$ is the total surface density, write $\Psi_j=\sqrt{\sigma/(2l)}\,\psi_j$ and measure time in units of $\hbar/E_l$. The dimensionless interaction parameter is
\[
 \lambda=\frac{(g+h)\sigma}{2l E_l}
         =2\pi(a+a_{12})l\sigma,
 \qquad (g,h)=\frac{4\pi\hbar^2}{m}(a,a_{12}),
\]
where $a,a_{12}$ are the 3-dimensional scattering lengths. Thus $r$ fixes the relative cost of a spin disturbance and $\lambda$ measures the density at fixed couplings.

Writing $x\in\mathbb R^2$ for the planar coordinate and $H=-\partial_z^2/2+|z|^p/2$, we obtain
\[
 i\partial_t\psi_j=\left(-\frac{\Delta_x}{2}+H+
 \frac{\lambda}{2}\big((1+r)|\psi_j|^2+(1-r)|\psi_{3-j}|^2\big)\right)\psi_j.
\]
Speeds in these units are multiplied by $\hbar/(ml)$ to recover physical speeds.

\subsection*{The common profile}

At equal populations the equilibrium solution is $\psi_1=\psi_2=e^{-i\mu t}u(z)$. Indeed, at fixed total density the spin part of the energy is minimized by taking equal densities. The gradient energy also decreases under this replacement, by
\[
 \left|\partial_z\sqrt{|\psi_1|^2+|\psi_2|^2}\right|^2
 \leq |\partial_z\psi_1|^2+|\partial_z\psi_2|^2.
\]
It remains to minimize a scalar functional.

\begin{defn}
For $p>0$ let $X_p$ consist of real functions in $H^1(\mathbb R)$ with $\int |z|^p u^2<\infty$. We denote by $E(\lambda)$ the minimum of
\[
 \mathcal E_\lambda(u)=T+W+\frac{\lambda}{2}I,\qquad
 T=\frac12\int |u'|^2,\quad W=\frac12\int |z|^pu^2,\quad I=\int u^4
\]
on the unit sphere of $L^2(\mathbb R)$ in $X_p$. We evaluate $T,W,I$ at the positive minimizer unless otherwise indicated.
\end{defn}

We collect the properties of the ground state needed below. Integrals without bounds are over the whole line unless a different interval is specified.

\begin{prop}
For $p>0$ and $\lambda\geq0$ there is a unique positive minimizer $u$. It is even and decreasing on the positive half-line. We have
\[
 (H+\lambda u^2)u=\mu u,\qquad
 \mu=E+\frac{\lambda}{2}I,\qquad E'=\frac I2,
\]
and $u,\mu$ depend real analytically on $\lambda$ locally, including at $0$.
\end{prop}

\begin{proof}
A bounded sequence in $X_p$ has uniformly small $L^2$ tails. Local compactness and the $H^1$ bound give compactness in $L^2$ and $L^4$. Thus a minimizing sequence has a limit along a subsequence giving the minimum. Taking the absolute value and then the symmetric decreasing rearrangement can only lower the energy. The Euler equation and uniqueness for the scalar initial value problem give strict positivity.

For $\lambda>0$ the energy is strictly convex in the density $\rho=u^2$. Indeed the kinetic term is $\int |\rho'|^2/(8\rho)$, convex by Cauchy-Schwarz, and $\int\rho^2$ is strictly convex. For $\lambda=0$ use simplicity of the linear ground state. This proves uniqueness. The equation excludes any interval on which $u$ is constant.

Put $L=H+\lambda u^2-\mu$. This operator has compact resolvent, $Lu=0$ and $L\geq0$ with simple kernel, since $u>0$. Equivalently, on smooth functions of compact support the ground state substitution gives
\[
 \langle uf,L(uf)\rangle=\frac12\int u^2|f'|^2.
\]
The linearization of the equation and normalization in $(u,\mu)$ is
\[
 (v,\alpha)\to
 \big((L+2\lambda u^2)v-\alpha u,\,2\langle u,v\rangle\big).
\]
On $u^\perp$ the quadratic form of $L+2\lambda u^2$ is coercive in $X_p$ by the spectral gap and the boundedness of $u$. Prescribing the component along $u$, solving on $u^\perp$ and then determining $\alpha$ gives an isomorphism onto $X_p^*\times\mathbb R$. The cubic map is analytic by Sobolev embedding in dimension $1$. The analytic implicit function theorem applies. The minimizers follow this local branch by compactness, uniqueness and convergence of the energies, which gives strong convergence in $X_p$. Finally, multiplication by $u$ gives the formula for $\mu$ and differentiation at the minimum gives $E'=I/2$.
\end{proof}

\section{Density and spin sound}

In the homogeneous calculation the eigenvectors describe the relative motion of the 2 components. In a layer we must also determine the dependence of the disturbance on $z$. Even at very long wavelengths the profile of the disturbance can differ from the equilibrium profile.

Fix $p,\lambda>0$ and use the operators
\[
 L=H+\lambda u^2-\mu,\qquad K_s=L+2s\lambda u^2.
\]
We use $s=1$ in the density channel and $s=r$ in the spin channel. For $s>0$ we have $K_s>0$ with bounded inverse, since $L\geq0$, $u>0$ and the spectrum is discrete.

\begin{thm}\label{sound}
For a balanced mixture the density and spin speeds satisfy $2c_+^2=F(1)$ and $2c_-^2=F(r)$, where
\[
 F(s)=\frac{1}{\langle u,K_s^{-1}u\rangle}
     =\min_{\langle u,v\rangle=1}
       \left(\langle v,Lv\rangle+2s\lambda\int u^2v^2\right)
\]
for $s>0$. The minimum is over $v\in X_p$ and the minimizer is unique and positive.
\end{thm}

\begin{proof}
Write $\psi_j=e^{-i\mu t}(u+a_j+i b_j)$, with $a_j,b_j$ real. Add or subtract the 2 linearized equations, and take a planar Fourier mode of wave number $k$. For the corresponding sums or differences $a,b$, and $\varepsilon=k^2/2$, we obtain
\[
 \partial_t a=(L+\varepsilon)b,\qquad
 -\partial_t b=(K_s+\varepsilon)a.
\]
In fact the additional real part in the $j$-th equation is
$\lambda u^2((1+r)a_j+(1-r)a_{3-j})$. Adding gives the coefficient $2\lambda u^2$, and subtracting gives $2r\lambda u^2$.

For a time harmonic solution of frequency $\omega$ we can eliminate $a$. The phase variable satisfies
\[
 (L+\varepsilon)b=\omega^2(K_s+\varepsilon)^{-1}b.
\]
At $\varepsilon=0$ the zero frequency solution has $b=u$. Impose $\langle u,b\rangle=1$ and solve for $(b,\omega^2)$ near $(u,0)$. The derivative in these variables sends $(w,d)$ to
\[
 (Lw-dK_s^{-1}u,\,\langle u,w\rangle).
\]
It is invertible since projection onto $u$ determines $d$ and $L$ has a gap on $u^\perp$. This gives an analytic branch in $\varepsilon$. Taking the scalar product with $u$ yields
\[
 \varepsilon=\omega^2\langle u,(K_s+\varepsilon)^{-1}b\rangle,\qquad
 \omega^2=\frac{k^2}{2\langle u,K_s^{-1}u\rangle}+O(k^4).
\]
The speed is the limit of $\omega/|k|$ on the positive branch.

The constrained minimum follows by Cauchy-Schwarz, with equality at $v=K_s^{-1}u/\langle u,K_s^{-1}u\rangle$. Replacing $v$ by $|v|$ and normalizing can only decrease the energy. The equation $K_sv=F(s)u$ then excludes a zero of the minimizer.
\end{proof}

How does the transverse average enter the density speed? Zaremba~\cite{Z} and Kavoulakis and Pethick~\cite{KP} studied sound along an elongated cloud. In a harmonic cylinder the Thomas-Fermi density averaged over the cross section is half its central value. This gives a factor $1/2$ in the squared speed. Stringari~\cite{Str} studied the corresponding hydrodynamic reductions for elongated and disk-shaped traps. In our layer the transverse compressibility law of Mu\~noz Mateo and Delgado~\cite{MD} follows directly from the linearization.

\begin{prop}\label{compress}
For the common ground state at $\lambda>0$ one has
\[
 F(1)=2\lambda\mu'(\lambda),\qquad c_+^2=\lambda\mu'(\lambda)>0.
\]
The minimizing vector for $s=1$ is $u+2\lambda\partial_\lambda u$.
\end{prop}

\begin{proof}
Differentiation of the stationary equation gives
\[
 K_1\partial_\lambda u=\mu' u-u^3,\qquad K_1u=2\lambda u^3.
\]
Hence $K_1(u+2\lambda\partial_\lambda u)=2\lambda\mu'u$. The vector in parentheses has scalar product $1$ with $u$, which proves the assertions.
\end{proof}

One can also write the minimizing vector in the form $v=uf$. The formula then reads
\[
 \frac{F(s)}{2s\lambda}
 =\inf_{\int u^2 f=1}\left\{\int u^4 f^2+
             \frac{1}{4s\lambda}\int u^2|f'|^2\right\}.
\]
It suffices to take smooth compactly supported $f$ by density, or to allow all locally absolutely continuous $f$ with $uf\in X_p$. The ground state identity extends to the latter class by cutoff and approximation. The constant $f=1$ keeps the transverse profile fixed. The derivative term shows why this approximation works better for spin sound when $r$ is small.

\subsection*{How long must the wavelength be?}

Theorem~\ref{sound} takes $k\to0$ at fixed positive coupling. Let $\Delta_\perp$ be the first positive eigenvalue of $L$. The frequency of the sound branch then becomes small compared with $\Delta_\perp$. When the spin coupling tends to zero, a small frequency alone ceases to characterize the sound regime. Indeed, at $s=0$ we have $K_0=L$ and the lowest frequency is exactly $k^2/2$.

\begin{prop}\label{dispersion}
Fix $p,\lambda>0$. Write $\varepsilon=k^2/2>0$ and let $\omega_s(k)$ be the lowest positive frequency in channel $s$. Whenever $0<F(s)\leq\Delta_\perp$, one has
\[
 0\leq\omega_s(k)^2-\varepsilon(\varepsilon+F(s))
 \leq \varepsilon^2\left(\frac{2s\lambda\|u^3\|_2}{\Delta_\perp}\right)^2.
\]
In particular, along any sequence with $r\downarrow0$ and $k\ne0$, one has $\omega_r(k)/(c_-|k|)\to1$ if and only if $k^2/r\to0$.
\end{prop}

\begin{proof}
Eliminating the phase variable from the linearized system gives
\[
 \omega_s(k)^2=\min_{v\ne0}
 \frac{\langle v,(K_s+\varepsilon)v\rangle}
      {\langle v,(L+\varepsilon)^{-1}v\rangle}.
\]
Indeed the reciprocal is the largest eigenvalue of the compact positive operator
$(K_s+\varepsilon)^{-1/2}(L+\varepsilon)^{-1}(K_s+\varepsilon)^{-1/2}$.
For $v=t u+y$ with $y\perp u$, the constraint defining $F(s)$ and the gap give
\[
 \langle v,(K_s+\varepsilon)v\rangle\geq
 (F(s)+\varepsilon)t^2+\varepsilon\|y\|^2,\qquad
 \langle v,(L+\varepsilon)^{-1}v\rangle\leq
 \frac{t^2}{\varepsilon}+\frac{\|y\|^2}{\Delta_\perp+\varepsilon}.
\]
The lower bound follows by comparing coefficients. For the upper bound take the minimizing vector $v_s=u+y_s$ of Theorem~\ref{sound}. Its denominator is at least $1/\varepsilon$ and its numerator is $F(s)+\varepsilon(1+\|y_s\|^2)$. Since $K_sv_s=F(s)u$,
\[
 \Delta_\perp\|y_s\|^2\leq\langle y_s,K_s y_s\rangle
 =-2s\lambda\langle y_s,u^3\rangle\leq2s\lambda\|y_s\|\,\|u^3\|.
\]
This gives the bound. Taking the scalar product with $u$ gives $F(r)=2r\lambda\langle u^3,v_r\rangle\sim2r\lambda I$. Thus the gap condition holds for small $r$. Dividing by $c_-^2 k^2=\varepsilon F(r)$ yields
\[
 \frac{\omega_r(k)^2}{c_-^2 k^2}=1+\frac{\varepsilon}{F(r)}(1+O(r^2)),
\]
uniformly in $k\ne0$, proving the equivalence.
\end{proof}

For example, if $k^2/r\to t>0$ the last ratio tends to $1+t/(4\lambda I)$ even though the frequency tends to zero. The gap hypothesis matters here. For the harmonic trap at $\lambda=4$ the numerical values are
\[
 F(r_{\rm Na})\simeq0.083,\qquad \Delta_\perp\simeq0.560,\qquad F(1)\simeq2.087,
\]
where $r_{\rm Na}=3.76/105.32$ as in Section 10. Thus the estimate applies to spin sound at these parameters. The density branch still has the slope of Theorem~\ref{sound}, but the proposition gives no bound on its curvature.

\section{A sharp bound at fixed density}

Let us vary the interaction ratio, keeping $\lambda$ fixed. The equilibrium profile stays the same throughout this operation. This allows us to study all mixtures by using a single positive operator.

\begin{thm}\label{env}
For $p,\lambda>0$ put
\[
 Q_p(\lambda,r)=\frac{F(r)}{rF(1)},\qquad A_p(\lambda)=\frac{I}{\mu'(\lambda)}.
\]
Then $Q_p$ extends continuously to $r=0,1$, with values $A_p$ and $1$, respectively. For $0<r<1$ we have
\[
 1<Q_p(\lambda,r)<r+(1-r)A_p(\lambda),\qquad
 (-1)^j\partial_r^j Q_p(\lambda,r)>0
\]
for every integer $j\geq1$. In particular $\sqrt r<c_-/c_+<1$.
\end{thm}

\begin{proof}
Denote the orthogonal projection onto $u^\perp$ by $P$, and let $D$ be the restriction of $L$ to this subspace. Set $b=Pu^3$ and let $W_0$ be the compression of multiplication by $u^2$ to $u^\perp$. Writing $v=u+y$ with $y\perp u$, the energy to be minimized becomes
\[
 2s\lambda I+4s\lambda\langle b,y\rangle+
 \langle y,(D+2s\lambda W_0)y\rangle.
\]
Completing the square gives an exact formula. With $w=D^{-1/2}b$ and $B=D^{-1/2}W_0D^{-1/2}$ it is
\[
 \frac{F(s)}{2s\lambda}
 =I-2s\lambda\langle w,(1+2s\lambda B)^{-1}w\rangle.
\]
Here $w\ne0$, since $u^3$ is not proportional to $u$. The bounded operator $B$ is positive with trivial kernel. For every $t>0$ and $j\geq1$ we have
\[
 \frac{d^j}{ds^j}\frac{s}{1+ts}
 =\frac{(-1)^{j-1}j!\,t^{j-1}}{(1+ts)^{j+1}}.
\]
The spectral theorem now gives all the strict derivative signs. At $s=0$ the quotient on the left of the preceding resolvent formula tends to $I$. At $s=1$ it equals $\mu'$. This gives the endpoints and strict convexity gives the upper chord bound. Finally $F$ itself is strictly increasing, by testing at the minimizer for the larger value of $s$. Thus $F(r)<F(1)$.
\end{proof}

The sharp bound is approached as the spin coupling tends to zero. At $r=0$ the spin mode itself has zero sound speed. Only the normalized quotient has been extended to this endpoint.

\begin{thm}\label{vir}
For the power potential $|z|^p/2$, put $C_p=2(p+1)/(2p+1)$. At every $\lambda>0$ we have
\[
 A_p(\lambda)-C_p
 =\frac{2(p+2)}{(2p+1)\mu'(\lambda)}T_p'(\lambda).
\]
Consequently $Q_p(\lambda,r)\leq C_p$ for all $0<r<1$ at a given density if and only if $T_p'(\lambda)\leq0$ there.
\end{thm}

\begin{proof}
The normalized dilation $a^{1/2}u(az)$ has energy
\[
 a^2 T+a^{-p}W+a\lambda I/2.
\]
The derivative vanishes at $a=1$. Eliminating $W$ by $pW=2T+\lambda I/2$ gives
\[
 2pE=2(p+2)T+(p+1)\lambda I.
\]
Differentiate, using $E'=I/2$ and $\mu'=I+\lambda I'/2$. We obtain
\[
 2(p+2)T'=-I-(p+1)\lambda I'
          =(2p+1)I-2(p+1)\mu'.
\]
Division by $(2p+1)\mu'$ proves the identity. The assertion about all mixtures follows from Theorem~\ref{env}.
\end{proof}

For a prescribed ratio $r$, a positive value of $T'$ is necessary for an excess above $C_p$. It may still be too small to produce an excess for this particular mixture. In fact, if $A_p(\lambda)>C_p$, there is a unique $r_c\in(0,1)$ at which $Q_p(\lambda,r_c)=C_p$. Precisely the mixtures with $0<r<r_c$ exceed the proposed bound.

\section{The low density expansion}

For a very dilute gas the transverse profile is close to the linear ground state. The first correction measures how much of the cube of that state lies in the excited levels. Let $\phi$ be the positive normalized ground state of $H$, of energy $e_0$. Write $R_0$ for the inverse of $H-e_0$ on $\phi^\perp$, extended by $0$ on $\phi$.

\begin{prop}\label{weak}
With $I_0=\int\phi^4$ and $D_p=\langle\phi^3,R_0\phi^3\rangle>0$, one has
\[
 Q_p(\lambda,r)=1+\frac{2D_p}{I_0}(1-r)\lambda+O(\lambda^2),
 \qquad T_p'(0)=-\frac{I_0}{2(p+2)}
\]
as $\lambda\downarrow0$, with a uniform remainder for $0\leq r\leq1$.
\end{prop}

\begin{proof}
Differentiate the ground state at $0$. The normalization removes the component along $\phi$, giving
\[
 u=\phi-\lambda R_0\phi^3+O(\lambda^2),\qquad
 I=I_0-4\lambda D_p+O(\lambda^2).
\]
The compressed inverse in the proof of Theorem~\ref{env} tends to $R_0$ with error $O(\lambda)$ uniformly in $s\in[0,1]$. Indeed one may add the projection onto $u$ to the compressed operator on the full space, invert using the gap at $0$, and project back. It follows that
\[
 \frac{F(s)}{2s\lambda}=I_0-(4+2s)\lambda D_p+O(\lambda^2).
\]
Here the quotient at $s=0$ is defined by continuity. Dividing the expansions at $s=r$ and $s=1$ gives the result. The formula for $T_p'(0)$ follows from the differentiated virial identity. Positivity of $D_p$ follows from the component of $\phi^3$ orthogonal to $\phi$.
\end{proof}

For $p=2$ one can sum the excited levels explicitly. The same transverse sum occurs in the perturbation theory of Tacla and Caves~\cite{TC} and in the calculation for cesium in~\cite{LA}.

\begin{prop}
In the harmonic trap we have
\[
 I_0=\frac1{\sqrt{2\pi}},\qquad
 D_2=I_0^2\log\frac4{2+\sqrt3}.
\]
Thus the initial slope of $Q_2$ is $\sqrt{2/\pi}\,(1-r)\log(8-4\sqrt3)$.
\end{prop}

\begin{proof}
For $\phi(z)=\pi^{-1/4}e^{-z^2/2}$ let $\phi_j$ be the normalized oscillator states with the usual Hermite polynomials. Integrating their generating function gives
\[
 \int \phi^4(z)e^{2zt-t^2}\,dz=I_0e^{-t^2/2},\qquad
 \langle\phi^3,\phi_{2j}\rangle
 =I_0\frac{(-1)^j\sqrt{(2j)!}}{4^j j!}.
\]
The odd coefficients vanish. The gap for the level $2j$ is $2j$, whence
\[
 \frac{D_2}{I_0^2}=\sum_{j\geq1}\frac{1}{2j\,16^j}\binom{2j}{j}
 =\int_0^{1/16}\frac{(1-4x)^{-1/2}-1}{2x}\,dx
 =\log\frac4{2+\sqrt3}.
\]
This gives the stated slope by Proposition~\ref{weak}.
\end{proof}

\section{The Thomas-Fermi profile}

At large density the layer expands. We scale the transverse coordinate so that the Thomas-Fermi profile, obtained by dropping the kinetic term, has support $[-1,1]$. Put
\[
 R=\left(\frac{p+1}{p}\lambda\right)^{1/(p+1)},\qquad
 b=\frac{2p}{p+1},\qquad \eta=R^{-p-2}.
\]
Thus $2\lambda=bR^{p+1}$. In this section $x=z/R$ is the rescaled transverse coordinate. Set $w(x)=\sqrt R\,u(Rx)$, $\rho=w^2$ and $\nu=2\mu/R^p$. The ground state equation becomes
\[
 -\eta w''+(|x|^p+b\rho-\nu)w=0,\qquad \int\rho=1.
\]
We first control the equilibrium profile. We will then take the limit in the sound problem itself. This avoids differentiating an asymptotic formula for $\mu$.

\begin{lem}\label{TF}
For every fixed $p>0$, as $\lambda\to\infty$ we have
\[
 \rho\longrightarrow \rho_0=\frac{(1-|x|^p)_+}{b}
 \quad\text{in }L^1\cap L^2,\qquad
 \eta\int |w'|^2\longrightarrow0,\qquad \nu\longrightarrow1.
\]
The densities converge uniformly on compact subintervals of $(-1,1)$.
\end{lem}

\begin{proof}
The energy multiplied by $2/R^p$ is
\[
 \eta\int |w'|^2+J(\rho),\qquad
 J(\rho)=\int\left(|x|^p\rho+\frac b2\rho^2\right).
\]
Our choice of $b$ gives $\int\rho_0=1$. Expanding the square and using the mass constraint gives the exact difference
\[
 J(\rho)-J(\rho_0)
 =\frac b2\int(\rho-\rho_0)^2+
   \int_{|x|>1}(|x|^p-1)\rho.
\]
Smooth compactly supported approximations to $\sqrt{\rho_0}$, normalized in $L^2$, give the upper bound $J(\rho_0)+o(1)$ for the minimum. Both terms on the right tend to zero, as does the scaled kinetic term. On $[-1,1]$ convergence in $L^2$ implies convergence in $L^1$, and the mass outside tends to zero. Multiplying the equation by $w$ gives
\[
 \nu=\eta\int|w'|^2+J(\rho)+\frac b2\int\rho^2\ \longrightarrow\
 \int(|x|^p+b\rho_0)\rho_0=1.
\]
On each half-interval monotonicity of $\rho$ and continuity of the limit give uniform convergence away from the endpoints and the origin, by comparison at points of a fine partition. At the maximum, $b\rho(0)\leq\nu$ by the equation. This supplies the missing upper bound at the origin, and monotonicity supplies the lower bound.
\end{proof}

The moment computation can now be performed before studying the response. For the uniform mean on $[-1,1]$ and $Y=1-|x|^p$ we have
\[
 E(Y)=\frac{p}{p+1},\qquad
 E(Y^2)=1-\frac2{p+1}+\frac1{2p+1}
       =\frac{2p^2}{(p+1)(2p+1)}.
\]
Consequently $2\int\rho_0^2=E(Y^2)/E(Y)^2=C_p$. The factor exceeds $1$ by the variance of $Y$ divided by its squared mean.

\begin{center}
\begin{tikzpicture}[x=3.0cm,y=2.65cm,font=\small]
 \draw[->] (-1.12,0)--(1.16,0) node[right] {$x$};
 \draw[->] (0,-.04)--(0,1.15) node[above] {$Y$};
 \foreach \x in {-1,1}{\draw (\x,.02)--(\x,-.02) node[below] {$\x$};}
 \node[below] at (0,0) {$0$};
 \draw[gray,dashed] (-1,0)--(-1,1)--(1,1)--(1,0);
 \foreach \pp/\col in {1/brown!85!black,2/blue!80!black,8/magenta!80!black}{
   \draw[very thick,\col,domain=-1:1,samples=101] plot (\x,{1-abs(\x)^\pp});
 }
 \draw[brown!85!black,very thick] (1.29,.79)--(1.54,.79) node[right] {$p=1$};
 \draw[blue!80!black,very thick] (1.29,.50)--(1.54,.50) node[right] {$p=2$};
 \draw[magenta!80!black,very thick] (1.29,.21)--(1.54,.21) node[right] {$p=8$};
\end{tikzpicture}
\hspace{9mm}
\begin{tabular}[b]{ccc}
\toprule
$p$ & $E(Y)$ & $C_p$\\
\midrule
$1$ & $1/2$ & $4/3$\\
$2$ & $2/3$ & $6/5$\\
$4$ & $4/5$ & $10/9$\\
$8$ & $8/9$ & $18/17$\\
$13$ & $13/14$ & $28/27$\\
$\infty$ & $1$ & $1$\\
\bottomrule
\end{tabular}

\small Thomas-Fermi densities divided by their central value. The last row is a limit.
\end{center}

There is a useful comparison with another sodium experiment. On a ball with $d$ transverse coordinates, radial integration replaces the uniform law of $|x|$ by $d t^{d-1}\,dt$ on $[0,1]$. The same moment calculation gives
\[
 \frac{E(Y^2)}{E(Y)^2}=\frac{2(p+d)}{2p+d}.
\]
For $p=d=2$ this gives $4/3$. In their elongated sodium sample Cominotti and collaborators~\cite{Com} distinguished the effective densities $n_0/2$ and $2n_0/3$ for the density and soft spin modes, respectively, with $n_0$ the peak density. See the discussion of the uncoupled case in their Supplemental Material. Their ratio is $4/3$. Here we have one confined coordinate and the corresponding factors are $2/3$ and $4/5$. The theorems below concern this one-coordinate geometry.

\subsection*{Localization of the response}

Let $v$ be the minimizing vector in Theorem~\ref{sound}, now rescaled to $\sqrt R\,v(Rx)$ and again denoted by $v$. Define
\[
 f_s=\frac{2F(s)}{R^p},\qquad m_s=\frac{f_s}{2sb}.
\]
The normalization becomes $\int wv=1$. The rescaled response equation and the ground state substitution $v=wa$ give
\[
 \begin{split}
 -\eta v''+\big(|x|^p+(1+2s)b\rho-\nu\big)v&=f_s w,\\
 m_s=\inf_{\int\rho a=1}
 \left(\int \rho^2a^2+\frac{\eta}{2sb}\int\rho |a'|^2\right)&\leq\int\rho^2.
 \end{split}
\]
The upper bound uses $a=1$. In particular $f_s$ is bounded uniformly in $0<s\leq1$ for large $R$. We need to know that the constraint cannot be satisfied by moving the response outside the limiting cloud.

\begin{lem}\label{tail}
For $\delta>0$ the positive minimizers satisfy
\[
 \int_{|x|>1+\delta}wv=O_\delta(\sqrt\eta)
\]
as $R\to\infty$, uniformly in $0<s\leq1$ at fixed $p$.
\end{lem}

\begin{proof}
Choose $x_0\in[1+\delta/2,1+\delta]$ with $w(x_0)v(x_0)\leq2/\delta$. On $[x_0,\infty)$ we have $|x|^p-\nu\geq c>0$ for large $R$, with $c$ depending only on $p,\delta$. Comparison with solutions for $-\eta\partial_x^2+c$ gives
\[
 w(x)\leq w(x_0)e^{-\sqrt{c/\eta}(x-x_0)},\qquad
 v(x)\leq v(x_0)+f_s w(x_0)/c.
\]
Indeed the first comparison uses the ground state equation, and the second uses $f_s w\leq f_s w(x_0)$. Both functions tend to zero at infinity. Integrate the product of the bounds, using $b w(x_0)^2\leq\nu$ and evenness.
\end{proof}

We can now establish both orders of limits without any uniform estimate on derivatives of the ground state at the edge.

\begin{thm}\label{limits}
For $p>0$ and each fixed $0<s\leq1$ we have $F(s)\sim s\lambda/R$ as $\lambda\to\infty$. In particular
\[
 \lim_{\lambda\to\infty}Q_p(\lambda,r)=1,\qquad
 \lim_{\lambda\to\infty} A_p(\lambda)=C_p
\]
for each fixed $0<r<1$.
\end{thm}

\begin{proof}
Cauchy-Schwarz on $[-1-\delta,1+\delta]$ and Lemma~\ref{tail} give
\[
 m_s\geq\int(wv)^2\geq
 \frac{(1-O_\delta(\sqrt\eta))^2}{2+2\delta}.
\]
For the upper bound take a fixed smooth function $a$ compactly supported in $(-1,1)$ and divide it by $\int\rho a$, assuming $\int\rho_0a\ne0$. At fixed $s$ the derivative cost tends to zero. Hence
\[
 \limsup m_s\leq \frac{\int\rho_0^2a^2}{(\int\rho_0a)^2}.
\]
Products $\rho_0a$ of this kind are dense in $L^2(-1,1)$, by cutting off the endpoints and using positivity on the remaining interval. Approximate the constant $1/2$ to obtain $1/2$ as upper bound. Letting $\delta\downarrow0$ gives $m_s\to1/2$. Since $F(s)=sbR^p m_s$, this gives the first assertion. Finally,
\[
 Q_p(\lambda,r)=\frac{m_r}{m_1},\qquad
 A_p(\lambda)=\frac{\int\rho^2}{m_1}.
\]
Lemma~\ref{TF} proves the 2 limits.
\end{proof}

For the harmonic trap the first assertion yields $c_+^2\sim R^2/3$ and $c_-^2\sim rR^2/3$. The central interaction energy is asymptotic to $R^2/2$. Thus both squared speeds acquire the same factor $2/3$ in this limit, in agreement with the Thomas-Fermi treatment of Abad, Sartori, Finazzi and Recati~\cite{Ab}. At fixed $r$ the enhancement disappears.

\begin{cor}\label{max}
For each $p>0$ set $B_p=\sup_{\lambda>0} A_p(\lambda)$. Then $C_p\leq B_p<\infty$. If $M_p(r)$ denotes the largest speed ratio $c_-/c_+$ over all densities, then
\[
 \frac{M_p(r)}{\sqrt r}=
 \sqrt{\max_{\lambda>0}Q_p(\lambda,r)}
\]
exists and decreases strictly from $\sqrt{B_p}$ to $1$ as $r$ runs from $0$ to $1$.
\end{cor}

\begin{proof}
The envelope $A_p$ is continuous with finite endpoint limits $1,C_p$. For fixed $r$ the continuous function $Q_p$ tends to $1$ at both ends and is strictly larger than $1$ in between. It attains its maximum in the interior. For $r_1<r_2$ test at a maximizer for $r_2$ and use strict decrease in Theorem~\ref{env}. At $0$ one may interchange the 2 suprema. At $1$ use the uniform upper bound $r+(1-r)B_p$.
\end{proof}

\section{The joint limit}

At large density, taking $r$ small makes it expensive to change the transverse spin profile. The exact coefficient of the derivative term in Section 5 is $\eta/(2br)$. Thus the spin wave remembers the full shape of the cloud when $r$ is of order $R^{-p-2}$.

\begin{defn}
For $0<\kappa<\infty$ define
\[
 \mathcal H_p(\kappa)=\inf_{\int_{-1}^1\rho_0 a=1}
 \left(\int_{-1}^1 \rho_0^2 a^2+\kappa\int_{-1}^1\rho_0|a'|^2\right),
 \qquad \rho_0(x)=\frac{1-|x|^p}{b}.
\]
We take locally absolutely continuous functions on $(-1,1)$ of finite displayed energy. Set $\mathcal H_p(0)=1/2$ and $\mathcal H_p(\infty)=C_p/2$.
\end{defn}

The weight vanishes at the 2 ends of the interval. We first specify how this affects the choice of test functions.

\begin{lem}\label{weighted}
For $0<\kappa<\infty$ the minimum exists and is unique. The same infimum is obtained by using smooth functions with compact support in $(-1,1)$.
\end{lem}

\begin{proof}
A sequence of bounded energy is bounded in $H^1$ on every compact subinterval. By weak compactness there and a diagonal extraction we obtain a locally uniform limit. On an interval of length $\delta$ at either end the integral of $|\rho_0 a|$ is bounded by $\sqrt\delta\,\|\rho_0a\|_2$. Thus the limit satisfies the constraint. Lower semicontinuity on increasing subintervals gives existence, and strict convexity gives uniqueness.

For approximation, first truncate the values of $a$ at $\pm N$ and let $N$ increase. The errors in both weighted norms tend to zero by dominated convergence. For bounded $a$ let $t=1-|x|$ and multiply by the cutoff
\[
 \chi_\delta(t)=
 \begin{cases}
 0 & t\leq\delta^2,\\
 \log(t/\delta^2)/|\log\delta| & \delta^2<t<\delta,\\
 1 & t\geq\delta .
 \end{cases}
\]
Since $\rho_0$ is comparable to $t$ at each endpoint, the extra squared derivative cost is bounded by a constant times
\[
 \frac{\|a\|_\infty^2}{|\log\delta|^2}\int_{\delta^2}^{\delta}\frac{dt}{t}
 =\frac{\|a\|_\infty^2}{|\log\delta|}.
\]
The remaining errors vanish by absolute continuity of the integrals. Smooth the function inside the interval and normalize to restore the constraint.
\end{proof}

We now let the 2 parameters vary together. The endpoint $\kappa=0$ includes fixed mixtures, and the endpoint $\kappa=\infty$ describes a spin coupling going to zero sufficiently fast.

\begin{thm}\label{joint}
Fix $p>0$. Along any sequence with $\lambda\to\infty$, $0<r<1$ and
\[
 \frac{R^{-p-2}}{2br}\longrightarrow\kappa\in[0,\infty],
 \qquad R=\left(\frac{p+1}{p}\lambda\right)^{1/(p+1)},
\]
we have $Q_p(\lambda,r)\to2\mathcal H_p(\kappa)$. The limit is a continuous strictly increasing function of $\kappa$, from $1$ to $C_p$.
\end{thm}

\begin{proof}
It suffices to study $m_r$ since $m_1\to1/2$. For $\kappa=0$ the lower and upper estimates of Theorem~\ref{limits} still apply, the derivative cost of each fixed test function tending to zero. For $0<\kappa<\infty$ a fixed smooth test function $a$ supported inside the interval, divided by $\int\rho a\to\int\rho_0 a\ne0$, gives the required upper bound, by Lemmas~\ref{TF} and~\ref{weighted}. For $\kappa=\infty$ use $a=1$.

For the lower bound with $\kappa>0$, pass to a subsequence realizing the lower limit. Write $a_R=v/w$ for the minimizers. On every compact subinterval of $(-1,1)$ the densities converge uniformly and stay bounded below. The energy bound gives local $H^1$ compactness in the weak topology and locally uniform convergence along a further subsequence to a function $a$. The mass constraint passes to the limit. Indeed, outside $[-1-\delta,1+\delta]$ use Lemma~\ref{tail}, and in the 2 strips $1-\delta<|x|<1+\delta$ use
\[
 \int_{1-\delta<|x|<1+\delta}\rho |a_R|
 \leq 2\sqrt\delta\,\|\rho a_R\|_2.
\]
We can now use lower semicontinuity on compact subintervals and exhaust $(-1,1)$. For $\kappa=\infty$ the local derivative norm tends to zero, forcing $a$ to be the constant $1$. This proves all the convergence assertions.

The infimum is concave in $\kappa$ and finite, hence continuous in the interior. At zero approximate $\rho_0 a=1/2$ as before. At infinity use the constant trial function and the same compactness argument with $\rho_0$ fixed. If the minimizer at a finite positive $\kappa$ were constant, the constraint would make it $1$. Its Euler equation would require $\rho_0^2$ proportional to $\rho_0$, which is impossible. Testing at the minimizer for the larger of 2 finite positive parameters proves strict increase. The endpoint limits then give strict increase on the closed interval as well.
\end{proof}

Near the endpoint $C_p$ the variational problem has an explicit first correction. We give it because it quantifies how slowly the spin mode must be allowed to change across the layer.

\begin{prop}\label{largek}
As $\kappa\to\infty$ we have
\[
 2\mathcal H_p(\kappa)
 =C_p-\frac{(p+1)^2}{3(2p+1)^2(p+3)(2p+3)}\,\frac1\kappa
 +O(\kappa^{-2})
\]
for each fixed $p>0$.
\end{prop}

\begin{proof}
Put $J=\int_{-1}^1\rho_0^2=C_p/2$. The primitive needed for the linear term in the energy is
\[
 G(x)=\int_0^x\rho_0(t)(\rho_0(t)-J)\,dt
     =\frac{x(1-|x|^p)^2}{b^2(2p+1)}.
\]
Write $a=1+y$, so $\int\rho_0 y=0$. Integrating by parts and completing the square gives the energy
\[
 J-\frac1\kappa\int\frac{G^2}{\rho_0}
 +\int \rho_0^2 y^2+
 \kappa\int\rho_0\left(y'-\frac{G}{\kappa\rho_0}\right)^2
\]
on $(-1,1)$. The integration is justified first for smooth trials as in Lemma~\ref{weighted}, using $G(\pm1)=0$, and then by approximation. For an upper bound take $y'=G/(\kappa\rho_0)$ and choose the constant to give zero weighted mean. This gives $\|y\|_\infty=O(\kappa^{-1})$. Finally
\[
 \int_{-1}^1\frac{G^2}{\rho_0}
 =\frac{2}{b^3(2p+1)^2}\int_0^1x^2(1-x^p)^3\,dx
 =\frac{(p+1)^2}{6(2p+1)^2(p+3)(2p+3)}.
\]
The lower and upper bounds agree to the stated order.
\end{proof}

At a given $\kappa$ we can avoid the unknown remainder in this expansion. For the harmonic trap a polynomial of degree $4$ suffices for a useful upper bound.

\begin{prop}\label{bracket}
For $p=2$ the limiting squared enhancement satisfies
\[
 \frac65-\frac{3}{875\kappa}
 \ \leq\ 2\mathcal H_2(\kappa)\ \leq\
 \frac65-\frac{3}{875(\kappa+1593/50050)}
\]
for every $\kappa>0$.
\end{prop}

\begin{proof}
The lower bound follows by dropping the 2 squares in the proof of Proposition~\ref{largek}. For the upper bound, take $a=1+tY$ with
\[
 Y(x)=\frac{3x^2}{40}-\frac{3x^4}{80}-\frac{33}{2800},
 \qquad \rho_0(x)=\frac34(1-x^2).
\]
Here $\int\rho_0 Y=0$ and $Y'=G/\rho_0$. Direct integration on $[-1,1]$ gives
\[
 U=\int\rho_0 |Y'|^2=\frac{3}{1750},\qquad
 V=\int\rho_0^2Y^2=\frac{4779}{87587500}.
\]
The energy is $3/5-2tU+t^2(\kappa U+V)$. Minimize in $t$ and use $V/U=1593/50050$.
\end{proof}

These estimates bound the limiting function. The finite density problem still involves the actual profile $\rho$ and the response $m_1$ of the density mode.

\section{The harmonic bound}

We return to the original coordinate $z$ and the potential $z^2/2$. The question is whether the moment ratio of the limiting parabola controls the sound speeds of the actual cloud, at every density.

\begin{thm}\label{six}
In a harmonic trap the transverse kinetic energy satisfies $T_2'(\lambda)<0$ at every $\lambda>0$. For the balanced mixture we have
\[
 1<Q_2(\lambda,r)<A_2(\lambda)<\frac65
\]
whenever $\lambda>0$ and $0<r<1$. The supremum over all such densities and coupling ratios is $6/5$.
\end{thm}

\begin{proof}
We will prove $F(1)/2>5\lambda I/6$. Indeed $F(1)/2=\lambda\mu'$, so this is precisely the strict bound on $A_2$. Theorems~\ref{env}, \ref{vir} and \ref{limits} then give the other assertions.

Put $\rho=u^2$. In this proof we work in the original coordinate and write
\[
 t=\lambda\rho,\qquad \alpha=-u'/u,\qquad \beta=\alpha',\qquad
 \langle f\rangle=\int_{\mathbb R} f\rho,\qquad P=\langle t\rangle=\lambda I.
\]
The ratio $\beta(0)/t(0)$ compares the curvature of $-\log u$ at the center with the interaction strength there. Our proof uses different estimates according to whether this ratio is at least $1/3$ or less than $1/3$.

\medskip
\noindent\textit{The logarithmic slope.}
The ground state equation and its derivative give
\[
 \beta=\alpha^2+2\mu-z^2-2t,\qquad
 \beta'=2\alpha(\beta+2t)-2z,\qquad t'=-2\alpha t.
\]
On $z>0$ we have $0\leq \alpha<z$. The first inequality follows from monotonicity of $u$. For the second let $\phi=e^{-z^2/2}$. The function $u'\phi-u\phi'$ vanishes at $0$ and at infinity, and has derivative $2(t+1/2-\mu)u\phi$. Indeed $u'$ tends to zero since $u$ is decreasing and convex on a sufficiently distant tail. The derivative integrates to zero on the half-line. Since $t+1/2-\mu$ is strictly decreasing and $u\phi>0$, the derivative must change sign exactly once, from positive to negative. Thus $u'\phi-u\phi'>0$ in the interior.

In fact $\beta>0$. We have $\beta(0)\geq0$, and equality would give $\beta'(0)=0$ and $\beta''(0)=-2$, contradicting $\alpha\geq0$ near zero. If $\beta$ ever reached zero it would have a local minimum with $\beta\leq0$ on the positive half-line. Indeed it cannot stay bounded above by a strictly negative constant on a tail. At such a minimum we would have
\[
 \alpha(\beta+2t)=z>0,\qquad \beta''=2\beta(\beta+2t)-8t\alpha^2-2<0,
\]
a contradiction. We obtain $\beta\leq2\mu$ and $\alpha(z)/z\to1$ from the first equation.

Write $m=\alpha/z$ for $z>0$, with $m(0)=\beta(0)$. We claim that $m'\geq0$. Substitution gives
\[
 (z^2\rho m')'=2z^2\rho(m^2+2tm-1).
\]
On any component of $\{m'<0\}$ the expression in parentheses on the right decreases strictly. At the left endpoint it is at most zero, by the differential equation, or by integration if this endpoint is zero. Hence $z^2\rho m'$ decreases strictly throughout the component. The component cannot end at a finite point and cannot continue to infinity since $m<1$ and $m\to1$.

We obtain the inequalities
\[
 \beta\geq \beta(0),\qquad z\geq \alpha(\beta+t)\qquad(z\geq0).
\]
Indeed $\beta=m+zm'$. Also $((\beta+t)\rho)'=-2z\rho$, and for $y\geq z>0$ we have $\rho(y)\leq\rho(z)e^{-m(z)(y^2-z^2)}$. Thus
\[
 (\beta+t)\rho(z)=2\int_z^\infty y\rho(y)\,dy\leq\frac{\rho(z)}{m(z)}.
\]
In particular the density has Gaussian decay, since $m(z)\geq \beta(0)>0$.

\medskip
\noindent\textit{Moving the mass.}
Let $X$ be smooth with compact support. Move the mass at $z$ to $z+\tau X(z)$ and multiply the total mass by $1+\tau$. The new positive amplitude $u_\tau$ satisfies
\[
 u_\tau(z+\tau X(z))^2=\frac{(1+\tau)\rho(z)}{1+\tau X'(z)}.
\]
For small $|\tau|$ this is a smooth variation. Set $v=2\partial_\tau u_\tau|_{\tau=0}$. Then
\[
 v=u-\frac{(\rho X)'}{u},\qquad \langle u,v\rangle_{L^2}=1.
\]
Such vectors are dense in the constraint of Theorem~\ref{sound} in the form norm. Indeed for any smooth compactly supported $y\perp u$ we obtain $v=u+y$ by taking
\[
 X(z)=-\frac1{\rho(z)}\int_{-\infty}^z u(s)y(s)\,ds.
\]
The primitive vanishes on both tails. Approximation by smooth functions of compact support followed by correction along one fixed test function of nonzero scalar product with $u$ proves density.

We use the linear forms and the quadratic form
\[
 \begin{split}
 D(X)&=\langle \beta X'\rangle,\qquad N(X)=\langle t X'\rangle,\\
 B(X)&=\left\langle (X'')^2+(6\beta+4t)(X')^2+4X^2\right\rangle .
 \end{split}
\]
Integration by parts in the equations for $\beta,t$ gives
\[
 D(X)=\langle(2z-4\alpha t)X\rangle,\qquad
 N(X)=\langle4\alpha tX\rangle,\qquad D(X)+N(X)=2\langle zX\rangle.
\]
All these formulas extend to $X$ equal to a linear function outside a compact set.

Let $G(\tau)=\mathcal E_\lambda(u_\tau)-\mu\int u_\tau^2$, using the energy functional on amplitudes of arbitrary norm. We claim that
\[
 \frac12\langle v,K_1v\rangle_{L^2}=G''(0)=P-N(X)+\frac14 B(X).
\]
The first equality follows from stationarity at $u$ and the second variation. For the other equality first keep mass $1$, so that the new amplitude is $u_\tau/\sqrt{1+\tau}$. With $J=1+\tau X'$ its kinetic energy is
\[
 \frac12\left\langle\left(\frac{\alpha}{J}+\frac{\tau X''}{2J^2}\right)^2\right\rangle .
\]
The second derivative at zero is
\[
 \left\langle 3\alpha^2(X')^2-3\alpha X'X''+\frac{(X'')^2}4\right\rangle
 =\left\langle\frac32 \beta(X')^2+\frac{(X'')^2}4\right\rangle.
\]
The potential and interaction energies give $\langle X^2\rangle$ and $\langle t(X')^2\rangle$. This yields $B(X)/4$ at fixed mass. Multiplying the fixed mass functional by $1+\tau$ leaves the second derivative unchanged by stationarity. The extra interaction term $\tau(1+\tau)\langle t/J\rangle/2$ gives $P-N(X)$, proving the claim.

\medskip
\noindent\textit{The first case.}
Suppose $\beta(0)\geq t(0)/3$. Then $3\beta\geq t$ everywhere. Cauchy-Schwarz gives
\[
 B(X)\geq6\langle t(X')^2\rangle+4\langle X^2\rangle
 \geq\frac{6N(X)^2}{P}+4\langle X^2\rangle.
\]
Completing the square yields
\[
 G''(0)-\frac56 P\geq \langle X^2\rangle+
 \frac{3}{2P}\left(N(X)-\frac P3\right)^2.
\]
The right hand side has strictly positive infimum. Otherwise $X$ would tend to zero in $L^2(\rho\,dz)$ along a sequence with $N(X)\to P/3$, whereas $N(X)=\langle4\alpha tX\rangle$ is continuous in this norm.

\medskip
\noindent\textit{The second case.}
Suppose now that $\theta=\beta(0)/t(0)<1/3$. At the center $6\beta+4t$ is now smaller than $6t$. We use the squared second derivative in $B$ to prove instead that
\[
 \left\langle (Y')^2+(4t-2\beta)Y^2\right\rangle\geq0
\]
for every smooth $Y$ constant on the tails. We construct a positive supersolution using the logarithmic slope.

First $\beta<2t+2\alpha^2$. The difference $\beta-2t-2\alpha^2$ starts strictly negative at zero. At a first zero on the positive half-line its derivative would be
\[
 -2z+8\alpha t-2\alpha\beta\leq \alpha(6t-4\beta)<0,
\]
by $z\geq \alpha(\beta+t)$. This is impossible. Next define, for $z\geq0$,
\[
 f(z)=\alpha(z)+\theta\int_z^\infty t(y)\,dy,\qquad
 \mathcal L=-\partial_z^2+2\alpha\partial_z+4t-2\beta .
\]
We have $f>0$ and $f'(0)=0$, so $f$ extends to an even $C^2$ function. Differentiating gives
\[
 \mathcal L f=2(z-\alpha\beta)-4\theta\alpha t+\theta(4t-2\beta)\int_z^\infty t(y)\,dy .
\]
The first 2 terms together are at least $(2-4\theta)\alpha t$ on the positive half-line. Where $\beta>2t$ we use $\alpha$ increasing and $t'=-2\alpha t$ to obtain
\[
 \int_z^\infty t(y)\,dy\leq\frac{t(z)}{2\alpha(z)},\qquad
 \mathcal L f\geq (2-4\theta)\alpha t-\theta(\beta-2t)t/\alpha\geq (2-6\theta)\alpha t.
\]
We conclude that $\mathcal L f\geq0$ everywhere. For compactly supported $Y$ the identity
\[
 \left\langle (Y')^2+(4t-2\beta)Y^2\right\rangle
 =\left\langle f^2\big((Y/f)'\big)^2+\frac{\mathcal L f}{f}Y^2\right\rangle
\]
proves the required inequality. Cutting off on the tails extends the inequality to the stated class, since $\beta,t$ are bounded.

Take $Y=X'$ and put $d=\langle \beta\rangle>0$. We find
\[
 B(X)\geq 8\langle \beta(X')^2\rangle+4\langle X^2\rangle
 \geq \frac8d D(X)^2+4\langle X^2\rangle .
\]
To recover $N(X)$, consider the quadratic form $C(X)=B(X)-8D(X)^2/d$ and its symmetric bilinear form. For the dilation $Z(z)=z$ we have
\[
 C(X,Z)=6D(X)+4N(X)+4\langle zX\rangle-8D(X)=6N(X),
 \qquad C(Z)=6P.
\]
Consequently
\[
 G''(0)-\frac56 P=\frac14 C(X-Z/3)+\frac2d D(X)^2
 \geq \langle (X-Z/3)^2\rangle+\frac2d D(X)^2.
\]
Again the infimum is strictly positive. Convergence to $Z/3$ in $L^2(\rho\,dz)$ would imply $D(X)\to d/3$ by the integral formula for $D$. This excludes convergence of the second square to zero.

In both cases the lower bound is uniform in $X$ at the given density. Taking the infimum over the dense class of variations gives $F(1)/2>5P/6$, as required.
\end{proof}

Why does $Z/3$ appear here? In the first case, equality in Cauchy-Schwarz would require $X'$ constant. Together with $N(X)=P/3$ this gives $X'=1/3$. In the second case the same dilation appears in $C(X-Z/3)$. It is exactly the motion predicted by the Thomas-Fermi law, since
\[
 \frac{R((1+\tau)\lambda)}{R(\lambda)}
 =(1+\tau)^{1/3}=1+\frac{\tau}{3}+O(\tau^2).
\]
At finite density both estimates give a strictly positive cost for this motion. The distinction between the cases concerns the proof. In the numerical calculation $\beta(0)/t(0)$ passes through $1/3$ near $\lambda=3.1312$ and is about $0.2340$ at $\lambda=4$. Thus the central density used for sodium in Section 10 falls under the second argument.

\section{Approach to the harmonic bound}

How close can one come to $6/5$ if the coupling ratio $r$ is prescribed? At large density the envelope tends to $6/5$. Yet at fixed $r$ the spin profile can adjust across the layer and the squared enhancement tends back to $1$.

We return to the notation of Section 5 with $p=2$. In particular $w(x)=\sqrt R\,u(Rx)$ denotes the rescaled amplitude again. We have
\[
 R=(3\lambda/2)^{1/3},\qquad \eta=R^{-4},\qquad b=4/3,\qquad
 \rho=w^2,\qquad q=\rho_0=(1-x^2)_+/b.
\]
At the edge of the cloud the squared derivative of $\sqrt q$ has a logarithmically divergent integral. Dalfovo, Pitaevskii and Stringari~\cite{DPS} obtained the logarithmic kinetic energy by studying the boundary of a 3-dimensional gas. Gallo and Pelinovsky~\cite{GP} justified the Painlev\'e II approximation of the ground state in dimensions $1,2,3$. Gallo~\cite{Ga} then expanded the energy in these dimensions, including the constant after the logarithm. We give a direct estimate in our normalization because the speed ratio also requires control of a derivative with respect to $\eta$.

\begin{lem}\label{edges}
Put $D(\eta)=\int |w'|^2$. As $\eta\downarrow0$ we have
\[
 \|\rho-q\|_2=O(\sqrt\eta),\qquad
 D(\eta)=\log R+O(1),\qquad \eta D'(\eta)=O(1)
\]
for the harmonic ground state of mass $1$.
\end{lem}

\begin{proof}
Set $\delta=\eta^{1/3}$. Take a fixed smooth function $\chi$ with $0\leq\chi\leq1$, equal to $0$ on $(-\infty,1]$ and to $1$ on $[2,\infty)$. Let
\[
 V=c_\delta\sqrt q\,\chi((1-|x|)/\delta),\qquad \int V^2=1.
\]
The deleted mass is $O(\delta^2)$, so $c_\delta=1+O(\delta^2)$. We have
\[
 \|V^2-q\|_2^2=O(\delta^3),\qquad
 \int\frac{|V''|^2}{q}=O(\delta^{-3}),\qquad
 \int |V'|^2=\frac1b\log(1/\delta)+O(1)=\log R+O(1).
\]
Here and below the quotient involving $V''$ is set to zero off its support. Indeed at distance $s=1-|x|\geq\delta$ from the endpoints we have $|V''|\leq C s^{-3/2}$. The cutoffs contribute $O(1)$ to the squared derivative norm and elsewhere the integrand inside the cloud is $c_\delta^2 x^2/(b(1-x^2))$.

Write $e=w-V$. Compare the 2 energies using the square identity of Lemma~\ref{TF} and expand $\int|w'|^2$ about $V$. This gives
\[
 \eta\int |e'|^2+\frac b2\|\rho-q\|_2^2+
 \int_{|x|>1}(x^2-1)\rho
 \leq C\eta+2\eta\left|\int V''e\right|.
\]
On the support of $V''$ we have $\sqrt q\,|w-\sqrt q|\leq|\rho-q|$, and similarly for $V$. Hence
\[
 \left|\int V''e\right|
 \leq C\eta^{-1/2}\big(\|\rho-q\|_2+\sqrt\eta\big).
\]
Absorbing the linear term proves the first assertion and gives $\|e'\|_2=O(1)$. Now $\int V'e'=-\int V''e=O(1)$, proving the formula for $D$. The energy identity for $\nu$ in Lemma~\ref{TF} also gives $\nu=1+O(\sqrt\eta)$.

For the derivative estimate we need a lower bound on
\[
 K=-\eta\partial_x^2+x^2-\nu+3b\rho .
\]
We show that $K\geq-\eta\partial_x^2+b\rho/2$ for all sufficiently small $\eta$. Temporarily write $\alpha=-u'/u$, $t=\lambda u^2$ in the original coordinate $z$. We have $t(0)=bR^2\rho(0)/2\to\infty$ and $\alpha'(0)\leq1$. Thus the second case of Theorem~\ref{six} applies and $\alpha'<2t+2\alpha^2$. In fact
\[
 \alpha'\leq 3t+\alpha^2.
\]
This holds when $\alpha^2\leq t$. At a first zero of $\alpha'-3t-\alpha^2$ we would therefore have $\alpha^2>t$ and
\[
 (\alpha'-3t-\alpha^2)'=-2z+10\alpha t\leq 2\alpha(4t-\alpha')<0
\]
by $z\geq \alpha(\alpha'+t)$. This proves the claim about $\alpha'$. Since $b\rho(x)=2t(Rx)/R^2$, the potential in $K$ is $(\alpha^2-\alpha'+4t)(Rx)/R^2\geq b\rho(x)/2$.

On the support of $V''$ we have $q\geq\delta/b$ and $\nu-x^2\geq bq/2$ for small $\eta$. The potential estimate gives $\nu-x^2\leq 5b\rho/2$, so $\rho\geq q/5$ there. For every test function $v$ we obtain
\[
 \left|\int w'v'\right|
 \leq\|e'\|_2\|v'\|_2+
 \left(\int\frac{|V''|^2}{\rho}\right)^{1/2}\left(\int\rho v^2\right)^{1/2}
 \leq C\eta^{-1/2}\langle v,Kv\rangle^{1/2}.
\]
Differentiate the normalized equation in $\eta$, denoting this derivative by a dot. The implicit function argument of Section 1 applies for each $\eta>0$. We get
\[
 K\dot w=w''+\dot\nu w,\qquad
 \int w\dot w=0,\qquad
 \langle\dot w,K\dot w\rangle=-\int w'\dot w'=-D'(\eta)/2.
\]
Applying the preceding inequality with $v=\dot w$ proves the last estimate.
\end{proof}

The logarithm now enters the speed ratio. We keep the spin correction separate since it depends on $r$.

\begin{prop}\label{losses}
For a harmonic trap, as $R\to\infty$ we have
\[
 \frac65-A_2(\lambda)=\frac{8\log R}{5R^4}+O(R^{-4}).
\]
If also $rR^4\to0$, then
\[
 A_2(\lambda)-Q_2(\lambda,r)\sim\frac8{875}rR^4
\]
along every such joint limit.
\end{prop}

\begin{proof}
We have $T_2=D(\eta)/(2R^2)$. By Lemma~\ref{edges},
\[
 T_2'=-\frac{D+2\eta D'}{3\lambda R^2}
     =-\frac{\log R+O(1)}{3\lambda R^2},\qquad
 I=\frac1R\left(\frac35+O(\sqrt\eta)\right).
\]
Thus $6\mu'=5I-8T_2'$ gives $2R\mu'=1+O(\sqrt\eta)$. Substitution in Theorem~\ref{vir} proves the first assertion.

For the second assertion put $\kappa=\eta/(2br)$ and use the square completion of Proposition~\ref{largek} with the actual density on the line. Set
\[
 J=\int\rho^2,\qquad G(x)=\int_0^x\rho(y)(\rho(y)-J)\,dy,\qquad
 U_\eta=\int\frac{G^2}{\rho}.
\]
We have $|G(x)|\leq C\rho(x)$ uniformly for large $R$. Indeed $\rho$ is bounded, $G(\infty)=0$ and for $x\geq0$ it suffices to bound $\int_x^\infty\rho$. On $x\geq2$ use the exponential comparison of Lemma~\ref{tail} starting at $x$. For $0\leq x\leq2$ use monotonicity up to $2$ and the same tail bound. Evenness gives the other half. By Lemma~\ref{TF} the integrands converge on compact subintervals of $(-1,1)$, and the bound $G^2/\rho\leq C^2\rho$ controls the remaining mass. Thus $U_\eta\to 3/1750$ by Proposition~\ref{bracket}.

The square completion now gives
\[
 J-\frac{U_\eta}{\kappa}\leq m_r
 \leq J-\frac{U_\eta}{\kappa}+O(\kappa^{-2}).
\]
For the lower bound one may first take smooth compactly supported trials, dense by approximation of $v=wa$ in the form domain. For the upper bound take $a=1+y$ with $y'=G/(\kappa\rho)$ and $\int\rho y=0$. Then $|y(x)|\leq C(1+|x|)/\kappa$ since the second moments of $\rho$ are uniformly bounded. Cutting off and normalizing again gives the same upper bound in the limit, since the tails decay exponentially. We have $\int\rho^2y^2=O(\kappa^{-2})$ uniformly. Finally $A_2-Q_2=(J-m_r)/m_1$, $m_1\to1/2$ and $\kappa^{-1}=2brR^4$. This proves the formula.
\end{proof}

We can now locate the peak to leading order, whether or not it is unique.

\begin{thm}\label{peak}
Let $\lambda_r$ be any maximizing density of $Q_2(\cdot,r)$ and put $L_r=\log(1/r)$. Then
\[
 \lambda_r\sim\frac23\left(\frac{175L_r}{8r}\right)^{3/8},
 \qquad
 \frac65-\frac{M_2(r)^2}{r}\sim 2\sqrt{\frac{8rL_r}{4375}}
\]
as $r\downarrow0$, where $M_2(r)$ denotes the maximum of $c_-/c_+$.
\end{thm}

\begin{proof}
By Theorem~\ref{six} and Corollary~\ref{max}, $Q_2(\lambda_r,r)\to6/5$. Every compact density interval, including the endpoint zero, has envelope strictly below $6/5$. Thus $\lambda_r\to\infty$. Theorem~\ref{joint} forces $rR^4\to0$ at the maximum since any finite limit of $\kappa$ would give a strictly smaller value.

Write $s=R^4$. In this regime Proposition~\ref{losses} gives
\[
 \frac65-Q_2(\lambda,r)\sim \frac25\frac{\log s}{s}+\frac8{875}rs .
\]
Take $s=y\sqrt{L_r/r}$ with $y>0$ fixed. The difference divided by $\sqrt{rL_r}$ tends to
\[
 H(y)=\frac1{5y}+\frac8{875}y .
\]
The same conclusion holds when $y$ varies and tends to a strictly positive finite limit. At a maximizer the normalized difference remains bounded, by comparison with $y=1$. The second term bounds $y$ from above. The first gives $s/\log s\geq c/\sqrt{rL_r}$, hence $\log s\geq L_r/3$ for small $r$ and then $y\geq c/3$.

Every limit point of the maximizing $y$ therefore minimizes $H$, by comparison with each fixed positive trial. The unique minimum occurs at $y=\sqrt{175/8}$ and equals $2\sqrt{8/4375}$. Using $\lambda=2s^{3/4}/3$ gives both equivalents.
\end{proof}

\subsection*{The constant after the logarithm}

For the harmonic envelope write
\[
 U(R)=R^4\left(\frac65-A_2(2R^3/3)\right).
\]
Proposition~\ref{losses} gives $U(R)=(8/5)\log R+O(1)$. To find the limit of the remainder we need the constant term of the kinetic energy and a separate argument for its derivative.

\begin{prop}\label{constant}
Let $W_\varepsilon$ be the positive decaying solution of
\[
 -\varepsilon^2W_\varepsilon''+(y^2-1)W_\varepsilon+W_\varepsilon^3=0
\]
on the line for small $\varepsilon>0$. Denote by $c_G$ the constant in Gallo's expansion
\[
 \int |W_\varepsilon'|^2=\frac23\log(1/\varepsilon)+c_G+o(1).
\]
Then the harmonic envelope satisfies
\[
 U(R)-\frac85\log R\longrightarrow\frac{6c_G-4}{5}
\]
as $R\to\infty$.
\end{prop}

\begin{proof}
To use the expansion of Gallo~\cite{Ga} in dimension $1$, set
\[
 W_\varepsilon(y)=\sqrt{b/\nu}\,w(\sqrt\nu\,y),\qquad
 \varepsilon=\sqrt\eta/\nu,\qquad
 D(\eta)=\frac{\sqrt\nu}{b}\int |W_\varepsilon'|^2 .
\]
Since $\nu=1+O(\sqrt\eta)$, this gives $D=\log R+3c_G/4+o(1)$. We will show that $\eta D'\to-1/4$. Direct differentiation of the remainder would require further justification.

Use the notation of Lemma~\ref{edges} and put $v=\eta\dot w$. By that proof $\langle v,Kv\rangle=O(\eta)$. The potential of $K$ dominates both $b\rho/2$ and $|x^2-\nu|/5$, since $\nu-x^2\leq5b\rho/2$. Consequently
\[
 \|v'\|_2=O(1),\qquad \|wv\|_2=O(\sqrt\eta),\qquad
 \int |x^2-\nu|v^2=O(\eta).
\]
Set $\delta=\eta^{1/3}$. The set $|x^2-\nu|\leq\delta$ has length $O(\delta)$, so
\[
 \|v\|_2^2\leq C\eta/\delta+C\delta\|v\|_\infty^2
 \leq C\delta^2+C\delta\|v\|_2
\]
by $\|v\|_\infty^2\leq2\|v\|_2\|v'\|_2$. Thus $\|v\|_2=O(\delta)$ and $\|v\|_\infty=O(\sqrt\delta)$. In particular
\[
 \int w|v|^3\leq\|wv\|_2\|v\|_2\|v\|_\infty=O(\eta),\qquad
 \eta\dot\nu=\eta D+2b\int w^3v=O(\sqrt\eta),
\]
where the second identity follows by pairing $Kv=\eta w''+\eta\dot\nu w$ with $w$.

Differentiate $D'=-2\langle\dot w,K\dot w\rangle$ and use $K\dot w=w''+\dot\nu w$ and $\langle\ddot w,w\rangle=-\|\dot w\|_2^2$. Substituting $D''=2\|\dot w'\|_2^2+2\langle w',\ddot w'\rangle$ gives
\[
 \eta^2D''=6\|v'\|_2^2-6\dot\nu\|v\|_2^2+\frac{12b}{\eta}\int wv^3=O(1).
\]
For $0<a<1$, Taylor's formula now yields
\[
 \eta D'(\eta)=\frac{D((1+a)\eta)-D(\eta)}a+O(a)
 =-\frac{\log(1+a)}{4a}+O(a)+o(1)
\]
as $\eta\downarrow0$ with $a$ fixed, the constant in $O(a)$ being independent of $a$. Letting $a\downarrow0$ proves the derivative limit. Finally the proof of Proposition~\ref{losses} gives $U(R)=(8/5)(D+2\eta D')/(2R\mu')$ with $2R\mu'=1+O(\sqrt\eta)$. This proves the assertion.
\end{proof}

\subsection*{How fast are the limits?}

The following table compares $U(R)/\log R$ with a difference in which the constant cancels. Put
\[
 S(R)=\frac{U(R)-U(R/2)}{\log 2},\qquad V(R)=U(R)-\frac85\log R.
\]
Both the quotient and $S(R)$ tend to $1.6$ by Proposition~\ref{constant}.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$R$ & $\lambda$ & $A_2$ & $U(R)/\log R$ & $S(R)$ & $V(R)$\\
\midrule
$3$ & $18$ & $1.18050245$ & $1.43754$ & $1.45895$ & $-0.1785$\\
$6$ & $144$ & $1.19801054$ & $1.43900$ & $1.44131$ & $-0.2885$\\
$12$ & $1152$ & $1.19982475$ & $1.46246$ & $1.52309$ & $-0.3418$\\
$24$ & $9216$ & $1.19998577$ & $1.48529$ & $1.56714$ & $-0.3646$\\
$48$ & $73728$ & $1.19999890$ & $1.50341$ & $1.58651$ & $-0.3739$\\
\bottomrule
\end{tabular}
\end{center}

We used the difference scheme of Section 11 up to $z=R+9$ with mesh $1/800$. Doubling the mesh size changes the last 3 columns by less than $2\cdot10^{-6}$. At $R=48$ the envelope is already within $1.1\cdot10^{-6}$ of $6/5$, while the quotient is still about $6\%$ below its limit.

For the peak calculation let $\widehat\lambda_r$ and $\widehat d_r$ be the leading terms in Theorem~\ref{peak} for the maximizing density and the deficit from $6/5$. We compare them with a numerical stationary point $\lambda_*$ and the corresponding deficit $d_*=6/5-Q_2(\lambda_*,r)$.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$r$ & $\lambda_*$ & $\widehat\lambda_r$ & $\lambda_*/\widehat\lambda_r$ & $d_*/\widehat d_r$\\
\midrule
$r_{\rm Na}$ & $15.79$ & $11.62$ & $1.359$ & $1.686$\\
$10^{-2}$ & $26.19$ & $21.14$ & $1.239$ & $1.492$\\
$10^{-3}$ & $66.32$ & $58.36$ & $1.136$ & $1.305$\\
$10^{-4}$ & $168.4$ & $154.2$ & $1.092$ & $1.218$\\
$10^{-5}$ & $425.6$ & $397.5$ & $1.071$ & $1.172$\\
$10^{-6}$ & $1068$ & $1009$ & $1.059$ & $1.144$\\
\bottomrule
\end{tabular}
\end{center}

We solved $\partial_\lambda Q_2=0$ between $0.75\widehat\lambda_r$ and $1.9\widehat\lambda_r$ and checked the change of sign from positive to negative. The last 2 columns change by less than $10^{-5}$ between meshes $1/400$ and $1/800$. These are local maxima in the numerical calculation. Even at $r=10^{-6}$ the leading term for the deficit is appreciably smaller than the numerical value. At the sodium coupling we therefore compute both sound speeds from the full response problem.

\section{Steep traps and the box limit}

For $p\to\infty$ the potential $|z|^p/2$ tends to zero inside $(-1,1)$ and to infinity outside. The limiting gas in a box still has to vanish at the walls. At finite density its profile cannot be constant. This gives a way of deciding the proposed inequality without numerical integration.

\begin{thm}\label{box}
Fix $\lambda>0$ and $0<r<1$. For the Dirichlet problem on $(-1,1)$ with zero interior potential let $Q_{\rm box}$ be the squared enhancement defined by the same constrained minima. Then
\[
 \lim_{p\to\infty} Q_p(\lambda,r)=Q_{\rm box}(\lambda,r)>1.
\]
In particular $Q_p(\lambda,r)>C_p$ for all sufficiently large finite $p$.
\end{thm}

\begin{proof}
Extend the positive box minimizer by zero. Its potential energy tends to zero by dominated convergence, giving the upper bound for the minimum energies. The minimizers $u_p$ on the line are bounded in $H^1$ and for $p\geq2$ the potential controls the second moment outside the box. Along a subsequence they converge weakly in $H^1$ and strongly in $L^2$ and $L^4$. For each $\delta>0$ their mass on $|z|>1+\delta$ is $O((1+\delta)^{-p})$. The limit belongs to $H^1_0(-1,1)$.

Lower semicontinuity identifies the limit as the unique positive box minimizer. Equality of the limiting energies then gives convergence of the kinetic energies and vanishing potential energy. Thus $u_p$ converges strongly in $H^1$, in particular uniformly, and $\mu_p$ converges to the box chemical potential.

For $s=1,r$ write $K_{s,p}$ for the transverse operator. It has a strictly positive lower bound uniform for all large $p$. Otherwise there would be unit vectors $v_p$ along a sequence with $\langle v_p,K_{s,p}v_p\rangle\to0$. Their kinetic and potential energies are bounded since $\mu_p$ is bounded. The same compactness argument would produce a unit vector in the box with form value at most zero. This contradicts strict positivity of $K_{s,{\rm box}}$.

The constrained minima now converge. For the upper bound test with the box minimizer for the response, divided by its scalar product with $u_p$. For the lower bound the uniform gap bounds the $L^2$ norms of the minimizing vectors, so their kinetic and potential energies are bounded too. Compactness preserves the constraint and lower semicontinuity gives the box minimum as a lower bound. Passing to the quotient proves convergence. The argument of Theorem~\ref{env} applies in the box since the profile is nonconstant. Finally $C_p\to1$.
\end{proof}

We know that the kinetic energy decreases initially. The preceding theorem and the virial identity force a subsequent increase in a sufficiently steep trap. To see that the increase eventually stops, we need an absolute bound on the kinetic energy. The scaled estimate of Lemma~\ref{TF} alone would allow it to grow.

\begin{lem}\label{Tzero}
For each fixed finite $p>0$, the transverse kinetic energy satisfies
\[
 \lim_{\lambda\to\infty}T_p(\lambda)=0
\]
in the power trap on the line.
\end{lem}

\begin{proof}
Use the scaled coordinate of Section 5. We construct a trial function from $w_0=\sqrt{\rho_0}$. Take $\delta=R^{-1}$ and $e=R^{-p-2}$. On $|x|<\delta$ replace $w_0$ by $w_0(\delta)$. On $1-e<|x|<1$ join $w_0(1-e)$ linearly to zero at the wall. Keep the rest unchanged and normalize in $L^2$. Call the result $w_*$.

Before normalization the density changes by $O(\delta^p)$ on the first interval and $O(e)$ on the outer intervals. The change of mass is $O(\delta^{p+1}+e^2)$. It follows that
\[
 \int(w_*^2-\rho_0)^2=O(\delta^{2p+1}+e^3).
\]
On $\delta<x<1/2$ we have $|w_0'|\leq C/x$, and on $1/2<x<1-e$ we have $|w_0'|\leq C/\sqrt{1-x}$. The linear part contributes $O(1)$ to the squared derivative norm. Hence
\[
 \int |w_*'|^2=O(\delta^{-1}+|\log e|+1).
\]
The trial function has support in $[-1,1]$. Comparing its energy with the minimum, subtracting $R^p J(\rho_0)/2$ and using the square identity of Lemma~\ref{TF}, we get
\[
 0\leq T_p(\lambda)\leq
 O\left(R^{-2}(\delta^{-1}+|\log e|+1)
        +R^p(\delta^{2p+1}+e^3)\right)=o(1).
\]
All constants here may depend on $p$.
\end{proof}

Combining the 2 limits gives a rigorous part of the predicted change in shape.

\begin{cor}
For every sufficiently large finite $p$, there exist $0<\lambda_1<\lambda_2$ at which $T_p$ has a strict local minimum and a strict local maximum, respectively.
\end{cor}

\begin{proof}
Fix, for example, $\lambda=1$ and $r=1/2$ in Theorem~\ref{box}. Theorems~\ref{env} and~\ref{vir} imply $T_p'(1)>0$ for large $p$. We have $T_p'(0)<0$ by Proposition~\ref{weak}, and some derivative after $1$ must be negative by Lemma~\ref{Tzero}. Minimize on $[0,1]$ and maximize on the interval from $1$ to such a point. Both extrema are interior and strict locally by analyticity.
\end{proof}

The order of the operations matters here too. In a fixed box the linear ground state $\cos(\pi z/2)$ already minimizes the kinetic energy. The repulsive nonlinear ground state has strictly larger kinetic energy by the Rayleigh principle. For finite $p$ the cloud can eventually expand beyond any fixed interval.

\section{Sodium in a harmonic trap}

Fava and collaborators~\cite{Fava} observed frictionless counterflow in sodium. Kim, Hong and Shin~\cite{KHS} followed rings in the density and magnetization of an equal mixture of the $m_F=\pm1$ states of $^{23}$Na with $F=1$. Microwave dressing suppressed conversion into $m_F=0$. Their scattering lengths, in Bohr radii, give
\[
 a/a_0=54.54(20),\qquad a_{12}/a_0=50.78(40),\qquad
 r_{\rm Na}=\frac{3.76}{105.32},\qquad \sqrt{r_{\rm Na}}\simeq0.18895.
\]
We use the central values throughout the calculations. For fixed $r$ the chord bound of Theorem~\ref{env} sharpens Theorem~\ref{six}. At every density we have
\[
 1<Q_2(\lambda,r)<r+(1-r)\frac65=\frac{6-r}{5}.
\]
Thus for $r=r_{\rm Na}$, rounding outwards, we obtain
\[
 0.18894<\sqrt r<\gamma<\sqrt{r(6-r)/5}<0.20637 .
\]

\subsection*{Where is the experiment on the density axis?}

The trap frequencies divided by $2\pi$ were $(5.4,8.0,571)$ Hz. With the sodium mass $m\simeq22.98977$ atomic mass units we obtain
\[
 l=\sqrt{\frac{\hbar}{m\omega_z}}\simeq0.8775\,\mu{\rm m},\qquad
 l\omega_z\simeq3.148\,{\rm mm/s}.
\]
The reported atom number was about $3\cdot10^6$ and the Thomas-Fermi radii about $(168,113,1.6)\,\mu{\rm m}$. For a parabolic ellipsoid of central density $n_0$, integration over the cloud and along the central column gives
\[
 N=\frac{8\pi}{15}n_0R_xR_yR_z,\qquad
 \sigma(0)=\frac43 n_0R_z=\frac{5N}{2\pi R_x R_y}.
\]
This gives $\sigma(0)\simeq126\,\mu{\rm m}^{-2}$ and $\lambda\simeq3.86$. The axial radius alone gives $\lambda\simeq(2/3)(R_z/l)^3\simeq4.04$. Both estimates use a parabolic cloud and rounded experimental parameters. We take $\lambda=4$ as an indicative central density.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$\lambda$ & $c_+$ & $c_-$ & $\gamma$ & $Q_2$ & $A_2$\\
\midrule
$1$      & $1.848$ & $0.357$ & $0.19319$ & $1.04537$ & $1.04740$\\
$2$      & $2.469$ & $0.484$ & $0.19609$ & $1.07699$ & $1.08107$\\
$4$      & $3.216$ & $0.641$ & $0.19940$ & $1.11371$ & $1.12175$\\
$8$      & $4.114$ & $0.830$ & $0.20184$ & $1.14118$ & $1.15639$\\
$15.791$ & $5.193$ & $1.052$ & $0.20265$ & $1.15027$ & $1.17768$\\
$20$     & $5.626$ & $1.140$ & $0.20256$ & $1.14925$ & $1.18253$\\
$50$     & $7.655$ & $1.537$ & $0.20079$ & $1.12932$ & $1.19348$\\
$100$    & $9.652$ & $1.917$ & $0.19866$ & $1.10547$ & $1.19699$\\
$200$    & $12.165$& $2.391$ & $0.19655$ & $1.08214$ & $1.19863$\\
\bottomrule
\end{tabular}

\small Model speeds in mm/s at fixed trap frequency and varying surface density.\\
The last column is the supremum of $Q_2$ over all mixtures at the indicated $\lambda$.
\end{center}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[gray!18] (0.0000,3.8000)--(0.0000,0.0000) node[below,black] {$0.3$};
\draw[gray!18] (2.2219,3.8000)--(2.2219,0.0000) node[below,black] {$1$};
\draw[gray!18] (4.7803,3.8000)--(4.7803,0.0000) node[below,black] {$4$};
\draw[gray!18] (6.4714,3.8000)--(6.4714,0.0000) node[below,black] {$10$};
\draw[gray!18] (7.7506,3.8000)--(7.7506,0.0000) node[below,black] {$20$};
\draw[gray!18] (9.4416,3.8000)--(9.4416,0.0000) node[below,black] {$50$};
\draw[gray!18] (10.7208,3.8000)--(10.7208,0.0000) node[below,black] {$100$};
\draw[gray!18] (12.0000,3.8000)--(12.0000,0.0000) node[below,black] {$200$};
\draw[gray!30] (12.0000,0.0000)--(0.0000,0.0000) node[left,black] {$1.00$};
\draw[gray!30] (12.0000,0.9500)--(0.0000,0.9500) node[left,black] {$1.05$};
\draw[gray!30] (12.0000,1.9000)--(0.0000,1.9000) node[left,black] {$1.10$};
\draw[gray!30] (12.0000,2.8500)--(0.0000,2.8500) node[left,black] {$1.15$};
\draw[gray!30] (12.0000,3.8000)--(0.0000,3.8000) node[left,black] {$1.20$};
\draw[->] (0,0)--(12.55,0) node[right] {$\lambda$};
\draw[->] (0,0)--(0,4.2);
\draw[dashed,gray] (0,3.8)--(12,3.8);
\draw[brown!85!black,very thick,line join=round] plot coordinates {
(0.0000,0.3014) (0.1200,0.3207) (0.2400,0.3411) (0.3600,0.3627) (0.4800,0.3856) (0.6000,0.4099)
(0.7200,0.4355) (0.8400,0.4626) (0.9600,0.4913) (1.0800,0.5215) (1.2000,0.5534) (1.3200,0.5871)
(1.4400,0.6225) (1.5600,0.6598) (1.6800,0.6989) (1.8000,0.7400) (1.9200,0.7831) (2.0400,0.8283)
(2.1600,0.8755) (2.2219,0.9006) (2.2800,0.9247) (2.4000,0.9761) (2.5200,1.0296) (2.6400,1.0852)
(2.7600,1.1428) (2.8800,1.2025) (3.0000,1.2641) (3.1200,1.3276) (3.2400,1.3928) (3.3600,1.4598)
(3.4800,1.5282) (3.5011,1.5404) (3.6000,1.5980) (3.7200,1.6690) (3.8400,1.7410) (3.9600,1.8137)
(4.0800,1.8871) (4.2000,1.9607) (4.3200,2.0344) (4.4400,2.1079) (4.5600,2.1810) (4.6800,2.2533)
(4.7803,2.3132) (4.8000,2.3248) (4.9200,2.3951) (5.0400,2.4640) (5.1600,2.5313) (5.1922,2.5491)
(5.2800,2.5969) (5.4000,2.6605) (5.5200,2.7221) (5.6400,2.7816) (5.7600,2.8388) (5.8800,2.8937)
(6.0000,2.9462) (6.0596,2.9715) (6.1200,2.9965) (6.2400,3.0443) (6.3600,3.0899) (6.4714,3.1301)
(6.4800,3.1332) (6.5614,3.1612) (6.6000,3.1742) (6.7200,3.2131) (6.8400,3.2498) (6.9600,3.2845)
(7.0800,3.3173) (7.2000,3.3482) (7.2197,3.3530) (7.3145,3.3760) (7.3200,3.3772) (7.4400,3.4046)
(7.5600,3.4304) (7.6800,3.4545) (7.7506,3.4681) (7.8000,3.4772) (7.8754,3.4908) (7.9200,3.4986)
(8.0400,3.5186) (8.1600,3.5373) (8.2800,3.5549) (8.4000,3.5713) (8.5200,3.5867) (8.6400,3.6011)
(8.7600,3.6146) (8.8800,3.6272) (9.0000,3.6390) (9.1200,3.6501) (9.2400,3.6603) (9.3600,3.6700)
(9.4416,3.6761) (9.4800,3.6789) (9.6000,3.6873) (9.7200,3.6951) (9.8400,3.7024) (9.9600,3.7092)
(10.0800,3.7156) (10.2000,3.7215) (10.3200,3.7270) (10.4400,3.7321) (10.5600,3.7369) (10.6800,3.7414)
(10.7208,3.7428) (10.8000,3.7455) (10.9200,3.7494) (11.0400,3.7530) (11.1600,3.7563) (11.2800,3.7594)
(11.4000,3.7623) (11.5200,3.7650) (11.6400,3.7675) (11.7600,3.7699) (11.8800,3.7720) (12.0000,3.7741)
};
\draw[blue!80!black,very thick,line join=round] plot coordinates {
(0.0000,0.2900) (0.1200,0.3085) (0.2400,0.3281) (0.3600,0.3488) (0.4800,0.3708) (0.6000,0.3941)
(0.7200,0.4186) (0.8400,0.4446) (0.9600,0.4720) (1.0800,0.5010) (1.2000,0.5315) (1.3200,0.5636)
(1.4400,0.5974) (1.5600,0.6330) (1.6800,0.6703) (1.8000,0.7095) (1.9200,0.7505) (2.0400,0.7934)
(2.1600,0.8382) (2.2219,0.8621) (2.2800,0.8850) (2.4000,0.9337) (2.5200,0.9842) (2.6400,1.0367)
(2.7600,1.0911) (2.8800,1.1472) (3.0000,1.2051) (3.1200,1.2646) (3.2400,1.3256) (3.3600,1.3880)
(3.4800,1.4516) (3.5011,1.4629) (3.6000,1.5162) (3.7200,1.5818) (3.8400,1.6479) (3.9600,1.7145)
(4.0800,1.7813) (4.2000,1.8480) (4.3200,1.9143) (4.4400,1.9800) (4.5600,2.0448) (4.6800,2.1085)
(4.7803,2.1606) (4.8000,2.1706) (4.9200,2.2311) (5.0400,2.2897) (5.1600,2.3461) (5.1922,2.3608)
(5.2800,2.4001) (5.4000,2.4515) (5.5200,2.5003) (5.6400,2.5461) (5.7600,2.5890) (5.8800,2.6288)
(6.0000,2.6654) (6.0596,2.6824) (6.1200,2.6989) (6.2400,2.7290) (6.3600,2.7560) (6.4714,2.7780)
(6.4800,2.7796) (6.5614,2.7938) (6.6000,2.8000) (6.7200,2.8172) (6.8400,2.8311) (6.9600,2.8418)
(7.0800,2.8493) (7.2000,2.8538) (7.2197,2.8542) (7.3145,2.8552) (7.3200,2.8552) (7.4400,2.8535)
(7.5600,2.8489) (7.6800,2.8415) (7.7506,2.8357) (7.8000,2.8311) (7.8754,2.8233) (7.9200,2.8181)
(8.0400,2.8024) (8.1600,2.7841) (8.2800,2.7633) (8.4000,2.7401) (8.5200,2.7147) (8.6400,2.6871)
(8.7600,2.6574) (8.8800,2.6259) (9.0000,2.5926) (9.1200,2.5576) (9.2400,2.5212) (9.3600,2.4834)
(9.4416,2.4570) (9.4800,2.4444) (9.6000,2.4044) (9.7200,2.3635) (9.8400,2.3218) (9.9600,2.2794)
(10.0800,2.2366) (10.2000,2.1933) (10.3200,2.1498) (10.4400,2.1062) (10.5600,2.0625) (10.6800,2.0188)
(10.7208,2.0040) (10.8000,1.9753) (10.9200,1.9320) (11.0400,1.8889) (11.1600,1.8462) (11.2800,1.8039)
(11.4000,1.7620) (11.5200,1.7206) (11.6400,1.6797) (11.7600,1.6394) (11.8800,1.5997) (12.0000,1.5607)
};
\draw[magenta!80!black,densely dotted] (4.7803,0.0000)--(4.7803,2.1606);
\fill[magenta!80!black] (4.7803,2.1606) circle(2pt);
\draw[magenta!80!black,densely dotted] (7.3145,0.0000)--(7.3145,2.8552);
\fill[magenta!80!black] (7.3145,2.8552) circle(2pt);
\node[brown!85!black] at (6.2,3.54) {$A_2$};
\node[blue!80!black] at (9.85,1.72) {$Q_2(\lambda,r_{\rm Na})$};
\node[magenta!80!black] at (7.30,2.38) {$15.79$};
\node[gray] at (1.45,4.08) {$C_2=6/5$};
\end{tikzpicture}

\small Harmonic confinement on a logarithmic density scale.\par The dots mark the experimental scale and the computed peak.
\end{center}

Solving $\partial_\lambda Q_2=0$ gives $\lambda\simeq15.7912$, $Q_2\simeq1.150272$ and $\gamma\simeq0.202646$. The increase in the speed ratio is about $7.25\%$ at this peak and $5.53\%$ at $\lambda=4$.

\subsection*{What was measured?}

Kim, Hong and Shin~\cite{KHS} used the same effective density $2n_0/3$ for both predictions. They fitted each ring radius to $q(t)=L\sin(ct/L+\theta_0)$ with $L=\sqrt{R_xR_y}$ and central speed $c$. Here are their results and our estimates at $\lambda=4$, in mm/s.

\begin{center}
\begin{tabular}{lrrr}
\toprule
 & Density speed & Spin speed & Ratio\\
\midrule
Common effective density~\cite{KHS} & $3.22(5)$ & $0.61(4)$ & $0.189(11)$\\
Layer calculation & $3.216$ & $0.641$ & $0.1994$\\
Separate trajectory fits~\cite{KHS} & $3.23(18)$ & $0.70(4)$ & $0.217$\\
\bottomrule
\end{tabular}
\end{center}

The density speed changes little. The predicted spin speed rises by about $5\%$, towards the central value of the fit. In the last row we divided the printed speeds ourselves. If their errors were uncorrelated, first order propagation would give
\[
 \frac{0.70}{3.23}
 \sqrt{\left(\frac{0.04}{0.70}\right)^2+
       \left(\frac{0.18}{3.23}\right)^2}\simeq0.017.
\]
A covariance between the fits would change this estimate.

The experimenters obtained their reported ratio from the same trajectories by a different procedure. For every time $t_-$ along the spin trajectory, they interpolated the time $t_+$ at which the density wave reached the same radius. A fit of $t_+=\gamma t_-+\beta$ gave $\gamma=0.193(22)$.

The following picture compares the 2 estimates with the interval just proved. The shaded band uses the central scattering lengths. The upper error bar uses the zero covariance assumption above. The lower one is the reported timing uncertainty.

\begin{center}
\begin{tikzpicture}[x=1.28cm,y=.80cm,font=\small]
\fill[brown!13] (2.8946,0) rectangle (4.6364,3.55);
\draw[brown!70!black,dashed] (2.8946,0)--(2.8946,3.55);
\draw[brown!70!black,dashed] (4.6364,0)--(4.6364,3.55);
\foreach \x/\lab in {0/0.16,1/0.17,2/0.18,3/0.19,4/0.20,5/0.21,6/0.22,7/0.23,8/0.24}{
 \draw[gray!25] (\x,0)--(\x,3.55);
 \draw (\x,0)--(\x,-.08) node[below] {$\lab$};
}
\draw[->] (0,0)--(8.35,0) node[right] {$\gamma$};
\node[left] at (0,3) {Separate fits};
\node[left] at (0,2) {Timing slope};
\node[left] at (0,1) {Layer at $\lambda=4$};
\draw[magenta!85!black,thick] (4.0,3)--(7.4,3) (4.0,2.85)--(4.0,3.15) (7.4,2.85)--(7.4,3.15);
\fill[magenta!85!black] (5.7,3) circle (2pt);
\draw[blue!75!black,thick] (1.1,2)--(5.5,2) (1.1,1.85)--(1.1,2.15) (5.5,1.85)--(5.5,2.15);
\fill[blue!75!black] (3.3,2) circle (2pt);
\fill[brown!65!black] (3.94,1) circle (2pt);
\node[right,brown!65!black] at (4.72,1) {$0.1994$};
\end{tikzpicture}
\end{center}

The quotient $0.217$ of the 2 fitted central speeds lies above the band. Its estimated error bar overlaps the band, and the timing slope lies inside it. The 2 estimates use the same observations.

\subsection*{Travel times}

How are the 2 ratios related? On a common radial interval of a stationary cloud the ray equations give
\[
 \frac{dt_\pm}{dq}=\frac1{c_\pm(q)},\qquad
 \frac{dt_+}{dt_-}=\gamma(q),\qquad
 \frac{t_+(q_2)-t_+(q_1)}{t_-(q_2)-t_-(q_1)}
 =\frac{\int_{q_1}^{q_2}\gamma(q)\,dq/c_-(q)}
        {\int_{q_1}^{q_2}dq/c_-(q)}.
\]
A constant ratio gives a straight line even in a cloud of varying density. With transverse relaxation each secant gives a weighted mean. A fitted slope can therefore differ from the local central value.

\begin{prop}
Suppose the 2 wave fronts move radially outwards with positive continuous speeds $c_\pm(q)$ on an interval. Let $q_1<\ldots<q_N$ be common radii, with $N\geq2$. The slope of the least squares fit of $t_+$ against $t_-$ with a free intercept lies between
\[
 \min_{[q_1,q_N]}\frac{c_-}{c_+}
 \quad\text{and}\quad
 \max_{[q_1,q_N]}\frac{c_-}{c_+}
\]
for every choice of strictly positive weights at the sample points.
\end{prop}

\begin{proof}
Put $x_i=t_-(q_i)$, $y_i=t_+(q_i)$ and denote the weights by $w_i$. Expanding the covariance and the variance in the regression formula gives the slope
\[
 \frac{\sum_{i<j} w_iw_j(x_j-x_i)(y_j-y_i)}
      {\sum_{i<j} w_iw_j(x_j-x_i)^2}.
\]
This is a weighted mean of the secant slopes. Each lies between the stated bounds by the travel time formula.
\end{proof}

In particular, suppose the local speeds along the ray are those of the harmonic layer at a fixed coupling ratio $r$ and an arbitrary positive continuous density. The fitted slope then lies strictly between $\sqrt r$ and $\sqrt{r(6-r)/5}$, independently of the shape of the density profile. This applies to ideal travel times in the model. Measurement errors can move a fitted value outside this interval.

For an illustration, integrate a parabolic ellipsoid in the transverse direction. This gives a column density proportional to $(1-q^2/L^2)^{3/2}$ along a radius of length $L$. Set
\[
 \lambda(q)=4\left(1-\frac{q^2}{L^2}\right)^{3/2},
 \qquad t_\pm(q)=\int_0^q\frac{du}{c_\pm(\lambda(u))}.
\]
At a fixed fraction of the radius, $L$ cancels from the ratio of the travel times.

\begin{center}
\begin{tabular}{lrrrr}
\toprule
$q/L$ & $0.25$ & $0.50$ & $0.75$ & $0.90$\\
\midrule
$t_+(q)/t_-(q)$ & $0.19925$ & $0.19874$ & $0.19751$ & $0.19601$\\
\bottomrule
\end{tabular}
\end{center}

For these simulated ratios we used $32$ Gauss-Legendre nodes with transverse mesh $1/800$. Halving the node count and doubling the mesh gives the same displayed ratios. Near the edge the density varies rapidly, limiting the use of local speeds.

The predicted shift $0.1994-0.18895\simeq0.0105$ at $\lambda=4$ is smaller than the timing uncertainty $0.022$ and comparable to the quoted uncertainty $0.011$ of $\gamma_0$. Both predictions depend on the same scattering lengths. A density sweep at fixed couplings would test the variation of $\gamma$ directly, since $\gamma_0$ stays constant.

Our calculation takes the long wavelength limit in the plane. Finite pulse widths, thermal corrections and the full radial motion are outside this model. The reported healing lengths give a way to compare the transverse scales of the modes.

\subsection*{How close is the experiment to the joint limit?}

Kim, Hong and Shin~\cite{KHS} report the ordering $\xi_n<R_z<\xi_s$. What does it mean for our variational problem? At total central density $n_0$ the density and spin healing lengths satisfy
\[
 \xi_n^2=\frac{\hbar^2}{m(g+h)n_0},\qquad
 \xi_s^2=\frac{\hbar^2}{m(g-h)n_0}.
\]
In the harmonic Thomas-Fermi approximation we have $(g+h)n_0=E_l R^2$ and $R_z=lR$. Hence $\xi_n=l/R$ and $\xi_s=l/(\sqrt r\,R)$. The coefficients of the derivative terms in the density and spin problems of Section 5 become
\[
 \kappa_n=\frac{3}{8R^4}=\frac38\left(\frac{\xi_n}{R_z}\right)^2,\qquad
 \kappa_s=\frac{3}{8rR^4}=\frac38\left(\frac{\xi_s}{R_z}\right)^2.
\]
With $R_z\simeq1.6\,\mu{\rm m}$ and $\xi_n,\xi_s$ about $0.5,2.6\,\mu{\rm m}$ respectively, this gives $\kappa_n\simeq0.037$ and $\kappa_s\simeq0.99$. In the model at $\lambda=4$ we have $R=6^{1/3}$, giving $\kappa_n\simeq0.0344$ and
\[
 \kappa=\kappa_s=\frac{6^{-4/3}}{2(4/3)r_{\rm Na}}\simeq0.96343.
\]
A transverse change of the spin profile thus carries a much larger derivative cost than the same change of the density profile. Can we use the limiting function of Theorem~\ref{joint} at this point? Proposition~\ref{bracket} and the finite density calculation give
\[
 1.19644<2\mathcal H_2(\kappa)<1.19656,\qquad
 Q_2(4,r_{\rm Na})\simeq1.11371.
\]
The theorem requires $R\to\infty$. Specifying $\kappa$ alone leaves the profile and the density response undetermined. At $\lambda=4$ we can separate the 2 contributions to the difference from $6/5$ by writing
\[
 \frac65-Q_2
 =\left(\frac65-A_2\right)+(A_2-Q_2)
 \simeq 0.07825+0.00803.
\]
Thus about $91\%$ of the shortfall is already present in the envelope. Even at vanishing relative spin coupling the enhancement at this density would only reach $A_2\simeq1.12175$.

\subsection*{What does each wave average?}

We can now draw the 2 averages from the introduction. Let $v_s$ be the minimizing vector in Theorem~\ref{sound}, in the original coordinate $z$. In the long wavelength limit the real amplitude of the wave is proportional to $K_s^{-1}u$, by the linearized equations of Section 2. Passing from amplitude to density introduces another factor $u$. In the variable $x=z/R$ the normalized profiles of the cloud and of the disturbances are therefore
\[
 \rho(x)=R u(Rx)^2,\qquad P_s(x)=R u(Rx)v_s(Rx),\qquad
 \int \rho=\int P_s=1.
\]
Taking the scalar product of $K_s v_s=F(s)u$ with $u$ gives $F(s)=2s\lambda\int u^3v_s$. In the notation of Section 5 this reads
\[
 m_s=\int \rho P_s,\qquad Q_2=\frac{m_r}{m_1},\qquad A_2=\frac{\int\rho^2}{m_1}.
\]
Thus we average the same equilibrium density, once with each wave as a weight.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[xshift=0cm]
\node at (3.03,4.35) {$\lambda=4$};
\draw[->] (0,0)--(6.32,0) node[right] {$x$};
\draw[->] (0,0)--(0,4.12);
\draw[gray!25] (6,1)--(0,1) node[left,black] {$0.2$};
\draw[gray!25] (6,2)--(0,2) node[left,black] {$0.4$};
\draw[gray!25] (6,3)--(0,3) node[left,black] {$0.6$};
\draw[gray!25] (6,4)--(0,4) node[left,black] {$0.8$};
\draw[gray!20] (0.750,4)--(0.750,0);
\draw[gray!20] (1.500,4)--(1.500,0);
\draw[gray!20] (2.250,4)--(2.250,0);
\draw[gray!20] (3.000,4)--(3.000,0);
\draw[gray!20] (3.750,4)--(3.750,0);
\draw[gray!20] (4.500,4)--(4.500,0);
\draw[gray!20] (5.250,4)--(5.250,0);
\draw (0,0)--(0,-.07) node[below] {$-2$};
\draw (1.5,0)--(1.5,-.07) node[below] {$-1$};
\draw (3,0)--(3,-.07) node[below] {$0$};
\draw (4.5,0)--(4.5,-.07) node[below] {$1$};
\draw (6,0)--(6,-.07) node[below] {$2$};
\draw[very thick,line join=round,brown!80!black,dashed] plot coordinates {
(0.0000,0.0002) (0.0375,0.0002) (0.0750,0.0003) (0.1125,0.0004) (0.1500,0.0006) (0.1875,0.0007)
(0.2250,0.0010) (0.2625,0.0013) (0.3000,0.0017) (0.3375,0.0022) (0.3750,0.0028) (0.4125,0.0036)
(0.4500,0.0046) (0.4875,0.0058) (0.5250,0.0074) (0.5625,0.0093) (0.6000,0.0117) (0.6375,0.0146)
(0.6750,0.0181) (0.7125,0.0224) (0.7500,0.0275) (0.7875,0.0337) (0.8250,0.0411) (0.8625,0.0499)
(0.9000,0.0602) (0.9375,0.0723) (0.9750,0.0865) (1.0125,0.1029) (1.0500,0.1218) (1.0875,0.1435)
(1.1250,0.1682) (1.1625,0.1962) (1.2000,0.2278) (1.2375,0.2633) (1.2750,0.3027) (1.3125,0.3464)
(1.3500,0.3945) (1.3875,0.4471) (1.4250,0.5045) (1.4625,0.5665) (1.5000,0.6332) (1.5375,0.7046)
(1.5750,0.7805) (1.6125,0.8608) (1.6500,0.9453) (1.6875,1.0337) (1.7250,1.1257) (1.7625,1.2210)
(1.8000,1.3191) (1.8375,1.4196) (1.8750,1.5221) (1.9125,1.6261) (1.9500,1.7311) (1.9875,1.8366)
(2.0250,1.9421) (2.0625,2.0472) (2.1000,2.1514) (2.1375,2.2543) (2.1750,2.3553) (2.2125,2.4542)
(2.2500,2.5505) (2.2875,2.6438) (2.3250,2.7339) (2.3625,2.8204) (2.4000,2.9031) (2.4375,2.9818)
(2.4750,3.0562) (2.5125,3.1261) (2.5500,3.1914) (2.5875,3.2518) (2.6250,3.3074) (2.6625,3.3580)
(2.7000,3.4035) (2.7375,3.4437) (2.7750,3.4787) (2.8125,3.5085) (2.8500,3.5328) (2.8875,3.5518)
(2.9250,3.5654) (2.9625,3.5735) (3.0000,3.5763) (3.0375,3.5735) (3.0750,3.5654) (3.1125,3.5518)
(3.1500,3.5328) (3.1875,3.5085) (3.2250,3.4787) (3.2625,3.4437) (3.3000,3.4035) (3.3375,3.3580)
(3.3750,3.3074) (3.4125,3.2518) (3.4500,3.1914) (3.4875,3.1261) (3.5250,3.0562) (3.5625,2.9818)
(3.6000,2.9031) (3.6375,2.8204) (3.6750,2.7339) (3.7125,2.6438) (3.7500,2.5505) (3.7875,2.4542)
(3.8250,2.3553) (3.8625,2.2543) (3.9000,2.1514) (3.9375,2.0472) (3.9750,1.9421) (4.0125,1.8366)
(4.0500,1.7311) (4.0875,1.6261) (4.1250,1.5221) (4.1625,1.4196) (4.2000,1.3191) (4.2375,1.2210)
(4.2750,1.1257) (4.3125,1.0337) (4.3500,0.9453) (4.3875,0.8608) (4.4250,0.7805) (4.4625,0.7046)
(4.5000,0.6332) (4.5375,0.5665) (4.5750,0.5045) (4.6125,0.4471) (4.6500,0.3945) (4.6875,0.3464)
(4.7250,0.3027) (4.7625,0.2633) (4.8000,0.2278) (4.8375,0.1962) (4.8750,0.1682) (4.9125,0.1435)
(4.9500,0.1218) (4.9875,0.1029) (5.0250,0.0865) (5.0625,0.0723) (5.1000,0.0602) (5.1375,0.0499)
(5.1750,0.0411) (5.2125,0.0337) (5.2500,0.0275) (5.2875,0.0224) (5.3250,0.0181) (5.3625,0.0146)
(5.4000,0.0117) (5.4375,0.0093) (5.4750,0.0074) (5.5125,0.0058) (5.5500,0.0046) (5.5875,0.0036)
(5.6250,0.0028) (5.6625,0.0022) (5.7000,0.0017) (5.7375,0.0013) (5.7750,0.0010) (5.8125,0.0007)
(5.8500,0.0006) (5.8875,0.0004) (5.9250,0.0003) (5.9625,0.0002) (6.0000,0.0002)
};
\draw[very thick,line join=round,blue!80!black] plot coordinates {
(0.0000,0.0006) (0.0375,0.0008) (0.0750,0.0010) (0.1125,0.0013) (0.1500,0.0018) (0.1875,0.0023)
(0.2250,0.0030) (0.2625,0.0039) (0.3000,0.0050) (0.3375,0.0064) (0.3750,0.0081) (0.4125,0.0104)
(0.4500,0.0131) (0.4875,0.0164) (0.5250,0.0206) (0.5625,0.0256) (0.6000,0.0317) (0.6375,0.0391)
(0.6750,0.0479) (0.7125,0.0584) (0.7500,0.0709) (0.7875,0.0856) (0.8250,0.1027) (0.8625,0.1226)
(0.9000,0.1456) (0.9375,0.1720) (0.9750,0.2021) (1.0125,0.2362) (1.0500,0.2744) (1.0875,0.3172)
(1.1250,0.3646) (1.1625,0.4168) (1.2000,0.4738) (1.2375,0.5357) (1.2750,0.6024) (1.3125,0.6737)
(1.3500,0.7494) (1.3875,0.8291) (1.4250,0.9125) (1.4625,0.9990) (1.5000,1.0881) (1.5375,1.1791)
(1.5750,1.2713) (1.6125,1.3642) (1.6500,1.4569) (1.6875,1.5488) (1.7250,1.6391) (1.7625,1.7273)
(1.8000,1.8127) (1.8375,1.8948) (1.8750,1.9731) (1.9125,2.0472) (1.9500,2.1169) (1.9875,2.1819)
(2.0250,2.2421) (2.0625,2.2974) (2.1000,2.3478) (2.1375,2.3935) (2.1750,2.4345) (2.2125,2.4710)
(2.2500,2.5033) (2.2875,2.5316) (2.3250,2.5562) (2.3625,2.5774) (2.4000,2.5956) (2.4375,2.6109)
(2.4750,2.6237) (2.5125,2.6343) (2.5500,2.6430) (2.5875,2.6500) (2.6250,2.6556) (2.6625,2.6599)
(2.7000,2.6633) (2.7375,2.6659) (2.7750,2.6678) (2.8125,2.6691) (2.8500,2.6701) (2.8875,2.6708)
(2.9250,2.6712) (2.9625,2.6714) (3.0000,2.6715) (3.0375,2.6714) (3.0750,2.6712) (3.1125,2.6708)
(3.1500,2.6701) (3.1875,2.6691) (3.2250,2.6678) (3.2625,2.6659) (3.3000,2.6633) (3.3375,2.6599)
(3.3750,2.6556) (3.4125,2.6500) (3.4500,2.6430) (3.4875,2.6343) (3.5250,2.6237) (3.5625,2.6109)
(3.6000,2.5956) (3.6375,2.5774) (3.6750,2.5562) (3.7125,2.5316) (3.7500,2.5033) (3.7875,2.4710)
(3.8250,2.4345) (3.8625,2.3935) (3.9000,2.3478) (3.9375,2.2974) (3.9750,2.2421) (4.0125,2.1819)
(4.0500,2.1169) (4.0875,2.0472) (4.1250,1.9731) (4.1625,1.8948) (4.2000,1.8127) (4.2375,1.7273)
(4.2750,1.6391) (4.3125,1.5488) (4.3500,1.4569) (4.3875,1.3642) (4.4250,1.2713) (4.4625,1.1791)
(4.5000,1.0881) (4.5375,0.9990) (4.5750,0.9125) (4.6125,0.8291) (4.6500,0.7494) (4.6875,0.6737)
(4.7250,0.6024) (4.7625,0.5357) (4.8000,0.4738) (4.8375,0.4168) (4.8750,0.3646) (4.9125,0.3172)
(4.9500,0.2744) (4.9875,0.2362) (5.0250,0.2021) (5.0625,0.1720) (5.1000,0.1456) (5.1375,0.1226)
(5.1750,0.1027) (5.2125,0.0856) (5.2500,0.0709) (5.2875,0.0584) (5.3250,0.0479) (5.3625,0.0391)
(5.4000,0.0317) (5.4375,0.0256) (5.4750,0.0206) (5.5125,0.0164) (5.5500,0.0131) (5.5875,0.0104)
(5.6250,0.0081) (5.6625,0.0064) (5.7000,0.0050) (5.7375,0.0039) (5.7750,0.0030) (5.8125,0.0023)
(5.8500,0.0018) (5.8875,0.0013) (5.9250,0.0010) (5.9625,0.0008) (6.0000,0.0006)
};
\draw[very thick,line join=round,magenta!85!black] plot coordinates {
(0.0000,0.0002) (0.0375,0.0003) (0.0750,0.0004) (0.1125,0.0005) (0.1500,0.0006) (0.1875,0.0008)
(0.2250,0.0011) (0.2625,0.0014) (0.3000,0.0018) (0.3375,0.0024) (0.3750,0.0031) (0.4125,0.0039)
(0.4500,0.0050) (0.4875,0.0064) (0.5250,0.0080) (0.5625,0.0101) (0.6000,0.0127) (0.6375,0.0158)
(0.6750,0.0196) (0.7125,0.0242) (0.7500,0.0298) (0.7875,0.0364) (0.8250,0.0443) (0.8625,0.0537)
(0.9000,0.0647) (0.9375,0.0776) (0.9750,0.0926) (1.0125,0.1100) (1.0500,0.1300) (1.0875,0.1530)
(1.1250,0.1790) (1.1625,0.2085) (1.2000,0.2416) (1.2375,0.2787) (1.2750,0.3199) (1.3125,0.3654)
(1.3500,0.4153) (1.3875,0.4698) (1.4250,0.5290) (1.4625,0.5928) (1.5000,0.6613) (1.5375,0.7344)
(1.5750,0.8118) (1.6125,0.8935) (1.6500,0.9791) (1.6875,1.0684) (1.7250,1.1610) (1.7625,1.2565)
(1.8000,1.3545) (1.8375,1.4545) (1.8750,1.5561) (1.9125,1.6589) (1.9500,1.7622) (1.9875,1.8656)
(2.0250,1.9686) (2.0625,2.0708) (2.1000,2.1717) (2.1375,2.2709) (2.1750,2.3679) (2.2125,2.4625)
(2.2500,2.5542) (2.2875,2.6428) (2.3250,2.7280) (2.3625,2.8095) (2.4000,2.8871) (2.4375,2.9607)
(2.4750,3.0300) (2.5125,3.0949) (2.5500,3.1553) (2.5875,3.2112) (2.6250,3.2623) (2.6625,3.3088)
(2.7000,3.3504) (2.7375,3.3872) (2.7750,3.4192) (2.8125,3.4462) (2.8500,3.4684) (2.8875,3.4856)
(2.9250,3.4979) (2.9625,3.5053) (3.0000,3.5078) (3.0375,3.5053) (3.0750,3.4979) (3.1125,3.4856)
(3.1500,3.4684) (3.1875,3.4462) (3.2250,3.4192) (3.2625,3.3872) (3.3000,3.3504) (3.3375,3.3088)
(3.3750,3.2623) (3.4125,3.2112) (3.4500,3.1553) (3.4875,3.0949) (3.5250,3.0300) (3.5625,2.9607)
(3.6000,2.8871) (3.6375,2.8095) (3.6750,2.7280) (3.7125,2.6428) (3.7500,2.5542) (3.7875,2.4625)
(3.8250,2.3679) (3.8625,2.2709) (3.9000,2.1717) (3.9375,2.0708) (3.9750,1.9686) (4.0125,1.8656)
(4.0500,1.7622) (4.0875,1.6589) (4.1250,1.5561) (4.1625,1.4545) (4.2000,1.3545) (4.2375,1.2565)
(4.2750,1.1610) (4.3125,1.0684) (4.3500,0.9791) (4.3875,0.8935) (4.4250,0.8118) (4.4625,0.7344)
(4.5000,0.6613) (4.5375,0.5928) (4.5750,0.5290) (4.6125,0.4698) (4.6500,0.4153) (4.6875,0.3654)
(4.7250,0.3199) (4.7625,0.2787) (4.8000,0.2416) (4.8375,0.2085) (4.8750,0.1790) (4.9125,0.1530)
(4.9500,0.1300) (4.9875,0.1100) (5.0250,0.0926) (5.0625,0.0776) (5.1000,0.0647) (5.1375,0.0537)
(5.1750,0.0443) (5.2125,0.0364) (5.2500,0.0298) (5.2875,0.0242) (5.3250,0.0196) (5.3625,0.0158)
(5.4000,0.0127) (5.4375,0.0101) (5.4750,0.0080) (5.5125,0.0064) (5.5500,0.0050) (5.5875,0.0039)
(5.6250,0.0031) (5.6625,0.0024) (5.7000,0.0018) (5.7375,0.0014) (5.7750,0.0011) (5.8125,0.0008)
(5.8500,0.0006) (5.8875,0.0005) (5.9250,0.0004) (5.9625,0.0003) (6.0000,0.0002)
};
\end{scope}
\begin{scope}[xshift=7.7cm]
\node at (3.03,4.35) {$\lambda=100$};
\draw[->] (0,0)--(6.32,0) node[right] {$x$};
\draw[->] (0,0)--(0,4.12);
\draw[gray!25] (6,1)--(0,1) node[left,black] {$0.2$};
\draw[gray!25] (6,2)--(0,2) node[left,black] {$0.4$};
\draw[gray!25] (6,3)--(0,3) node[left,black] {$0.6$};
\draw[gray!25] (6,4)--(0,4) node[left,black] {$0.8$};
\draw[gray!20] (0.750,4)--(0.750,0);
\draw[gray!20] (1.500,4)--(1.500,0);
\draw[gray!20] (2.250,4)--(2.250,0);
\draw[gray!20] (3.000,4)--(3.000,0);
\draw[gray!20] (3.750,4)--(3.750,0);
\draw[gray!20] (4.500,4)--(4.500,0);
\draw[gray!20] (5.250,4)--(5.250,0);
\draw (0,0)--(0,-.07) node[below] {$-2$};
\draw (1.5,0)--(1.5,-.07) node[below] {$-1$};
\draw (3,0)--(3,-.07) node[below] {$0$};
\draw (4.5,0)--(4.5,-.07) node[below] {$1$};
\draw (6,0)--(6,-.07) node[below] {$2$};
\draw[very thick,line join=round,brown!80!black,dashed] plot coordinates {
(0.0000,0.0000) (0.0375,0.0000) (0.0750,0.0000) (0.1125,0.0000) (0.1500,0.0000) (0.1875,0.0000)
(0.2250,0.0000) (0.2625,0.0000) (0.3000,0.0000) (0.3375,0.0000) (0.3750,0.0000) (0.4125,0.0000)
(0.4500,0.0000) (0.4875,0.0000) (0.5250,0.0000) (0.5625,0.0000) (0.6000,0.0000) (0.6375,0.0000)
(0.6750,0.0000) (0.7125,0.0000) (0.7500,0.0000) (0.7875,0.0000) (0.8250,0.0000) (0.8625,0.0000)
(0.9000,0.0000) (0.9375,0.0000) (0.9750,0.0000) (1.0125,0.0000) (1.0500,0.0000) (1.0875,0.0000)
(1.1250,0.0001) (1.1625,0.0002) (1.2000,0.0004) (1.2375,0.0012) (1.2750,0.0029) (1.3125,0.0066)
(1.3500,0.0145) (1.3875,0.0295) (1.4250,0.0562) (1.4625,0.0997) (1.5000,0.1652) (1.5375,0.2556)
(1.5750,0.3711) (1.6125,0.5082) (1.6500,0.6610) (1.6875,0.8229) (1.7250,0.9881) (1.7625,1.1522)
(1.8000,1.3124) (1.8375,1.4673) (1.8750,1.6164) (1.9125,1.7596) (1.9500,1.8970) (1.9875,2.0288)
(2.0250,2.1553) (2.0625,2.2767) (2.1000,2.3929) (2.1375,2.5042) (2.1750,2.6106) (2.2125,2.7122)
(2.2500,2.8089) (2.2875,2.9009) (2.3250,2.9881) (2.3625,3.0705) (2.4000,3.1482) (2.4375,3.2212)
(2.4750,3.2894) (2.5125,3.3530) (2.5500,3.4118) (2.5875,3.4659) (2.6250,3.5152) (2.6625,3.5599)
(2.7000,3.5999) (2.7375,3.6351) (2.7750,3.6657) (2.8125,3.6915) (2.8500,3.7127) (2.8875,3.7291)
(2.9250,3.7409) (2.9625,3.7479) (3.0000,3.7503) (3.0375,3.7479) (3.0750,3.7409) (3.1125,3.7291)
(3.1500,3.7127) (3.1875,3.6915) (3.2250,3.6657) (3.2625,3.6351) (3.3000,3.5999) (3.3375,3.5599)
(3.3750,3.5152) (3.4125,3.4659) (3.4500,3.4118) (3.4875,3.3530) (3.5250,3.2894) (3.5625,3.2212)
(3.6000,3.1482) (3.6375,3.0705) (3.6750,2.9881) (3.7125,2.9009) (3.7500,2.8089) (3.7875,2.7122)
(3.8250,2.6106) (3.8625,2.5042) (3.9000,2.3929) (3.9375,2.2767) (3.9750,2.1553) (4.0125,2.0288)
(4.0500,1.8970) (4.0875,1.7596) (4.1250,1.6164) (4.1625,1.4673) (4.2000,1.3124) (4.2375,1.1522)
(4.2750,0.9881) (4.3125,0.8229) (4.3500,0.6610) (4.3875,0.5082) (4.4250,0.3711) (4.4625,0.2556)
(4.5000,0.1652) (4.5375,0.0997) (4.5750,0.0562) (4.6125,0.0295) (4.6500,0.0145) (4.6875,0.0066)
(4.7250,0.0029) (4.7625,0.0012) (4.8000,0.0004) (4.8375,0.0002) (4.8750,0.0001) (4.9125,0.0000)
(4.9500,0.0000) (4.9875,0.0000) (5.0250,0.0000) (5.0625,0.0000) (5.1000,0.0000) (5.1375,0.0000)
(5.1750,0.0000) (5.2125,0.0000) (5.2500,0.0000) (5.2875,0.0000) (5.3250,0.0000) (5.3625,0.0000)
(5.4000,0.0000) (5.4375,0.0000) (5.4750,0.0000) (5.5125,0.0000) (5.5500,0.0000) (5.5875,0.0000)
(5.6250,0.0000) (5.6625,0.0000) (5.7000,0.0000) (5.7375,0.0000) (5.7750,0.0000) (5.8125,0.0000)
(5.8500,0.0000) (5.8875,0.0000) (5.9250,0.0000) (5.9625,0.0000) (6.0000,0.0000)
};
\draw[very thick,line join=round,blue!80!black] plot coordinates {
(0.0000,0.0000) (0.0375,0.0000) (0.0750,0.0000) (0.1125,0.0000) (0.1500,0.0000) (0.1875,0.0000)
(0.2250,0.0000) (0.2625,0.0000) (0.3000,0.0000) (0.3375,0.0000) (0.3750,0.0000) (0.4125,0.0000)
(0.4500,0.0000) (0.4875,0.0000) (0.5250,0.0000) (0.5625,0.0000) (0.6000,0.0000) (0.6375,0.0000)
(0.6750,0.0000) (0.7125,0.0000) (0.7500,0.0000) (0.7875,0.0000) (0.8250,0.0000) (0.8625,0.0000)
(0.9000,0.0000) (0.9375,0.0000) (0.9750,0.0000) (1.0125,0.0000) (1.0500,0.0001) (1.0875,0.0002)
(1.1250,0.0007) (1.1625,0.0021) (1.2000,0.0056) (1.2375,0.0139) (1.2750,0.0324) (1.3125,0.0706)
(1.3500,0.1428) (1.3875,0.2674) (1.4250,0.4621) (1.4625,0.7349) (1.5000,1.0751) (1.5375,1.4498)
(1.5750,1.8130) (1.6125,2.1213) (1.6500,2.3494) (1.6875,2.4948) (1.7250,2.5714) (1.7625,2.6004)
(1.8000,2.6016) (1.8375,2.5896) (1.8750,2.5734) (1.9125,2.5578) (1.9500,2.5447) (1.9875,2.5344)
(2.0250,2.5265) (2.0625,2.5207) (2.1000,2.5163) (2.1375,2.5131) (2.1750,2.5106) (2.2125,2.5087)
(2.2500,2.5072) (2.2875,2.5060) (2.3250,2.5050) (2.3625,2.5042) (2.4000,2.5036) (2.4375,2.5030)
(2.4750,2.5026) (2.5125,2.5022) (2.5500,2.5018) (2.5875,2.5016) (2.6250,2.5013) (2.6625,2.5011)
(2.7000,2.5009) (2.7375,2.5008) (2.7750,2.5007) (2.8125,2.5006) (2.8500,2.5005) (2.8875,2.5004)
(2.9250,2.5004) (2.9625,2.5004) (3.0000,2.5004) (3.0375,2.5004) (3.0750,2.5004) (3.1125,2.5004)
(3.1500,2.5005) (3.1875,2.5006) (3.2250,2.5007) (3.2625,2.5008) (3.3000,2.5009) (3.3375,2.5011)
(3.3750,2.5013) (3.4125,2.5016) (3.4500,2.5018) (3.4875,2.5022) (3.5250,2.5026) (3.5625,2.5030)
(3.6000,2.5036) (3.6375,2.5042) (3.6750,2.5050) (3.7125,2.5060) (3.7500,2.5072) (3.7875,2.5087)
(3.8250,2.5106) (3.8625,2.5131) (3.9000,2.5163) (3.9375,2.5207) (3.9750,2.5265) (4.0125,2.5344)
(4.0500,2.5447) (4.0875,2.5578) (4.1250,2.5734) (4.1625,2.5896) (4.2000,2.6016) (4.2375,2.6004)
(4.2750,2.5714) (4.3125,2.4948) (4.3500,2.3494) (4.3875,2.1213) (4.4250,1.8130) (4.4625,1.4498)
(4.5000,1.0751) (4.5375,0.7349) (4.5750,0.4621) (4.6125,0.2674) (4.6500,0.1428) (4.6875,0.0706)
(4.7250,0.0324) (4.7625,0.0139) (4.8000,0.0056) (4.8375,0.0021) (4.8750,0.0007) (4.9125,0.0002)
(4.9500,0.0001) (4.9875,0.0000) (5.0250,0.0000) (5.0625,0.0000) (5.1000,0.0000) (5.1375,0.0000)
(5.1750,0.0000) (5.2125,0.0000) (5.2500,0.0000) (5.2875,0.0000) (5.3250,0.0000) (5.3625,0.0000)
(5.4000,0.0000) (5.4375,0.0000) (5.4750,0.0000) (5.5125,0.0000) (5.5500,0.0000) (5.5875,0.0000)
(5.6250,0.0000) (5.6625,0.0000) (5.7000,0.0000) (5.7375,0.0000) (5.7750,0.0000) (5.8125,0.0000)
(5.8500,0.0000) (5.8875,0.0000) (5.9250,0.0000) (5.9625,0.0000) (6.0000,0.0000)
};
\draw[very thick,line join=round,magenta!85!black] plot coordinates {
(0.0000,0.0000) (0.0375,0.0000) (0.0750,0.0000) (0.1125,0.0000) (0.1500,0.0000) (0.1875,0.0000)
(0.2250,0.0000) (0.2625,0.0000) (0.3000,0.0000) (0.3375,0.0000) (0.3750,0.0000) (0.4125,0.0000)
(0.4500,0.0000) (0.4875,0.0000) (0.5250,0.0000) (0.5625,0.0000) (0.6000,0.0000) (0.6375,0.0000)
(0.6750,0.0000) (0.7125,0.0000) (0.7500,0.0000) (0.7875,0.0000) (0.8250,0.0000) (0.8625,0.0000)
(0.9000,0.0000) (0.9375,0.0000) (0.9750,0.0000) (1.0125,0.0000) (1.0500,0.0000) (1.0875,0.0000)
(1.1250,0.0001) (1.1625,0.0004) (1.2000,0.0010) (1.2375,0.0026) (1.2750,0.0063) (1.3125,0.0145)
(1.3500,0.0311) (1.3875,0.0625) (1.4250,0.1170) (1.4625,0.2039) (1.5000,0.3309) (1.5375,0.5009)
(1.5750,0.7097) (1.6125,0.9465) (1.6500,1.1965) (1.6875,1.4449) (1.7250,1.6798) (1.7625,1.8935)
(1.8000,2.0821) (1.8375,2.2450) (1.8750,2.3833) (1.9125,2.4991) (1.9500,2.5948) (1.9875,2.6730)
(2.0250,2.7361) (2.0625,2.7863) (2.1000,2.8256) (2.1375,2.8558) (2.1750,2.8783) (2.2125,2.8946)
(2.2500,2.9059) (2.2875,2.9130) (2.3250,2.9170) (2.3625,2.9185) (2.4000,2.9180) (2.4375,2.9162)
(2.4750,2.9134) (2.5125,2.9100) (2.5500,2.9061) (2.5875,2.9021) (2.6250,2.8981) (2.6625,2.8942)
(2.7000,2.8906) (2.7375,2.8872) (2.7750,2.8842) (2.8125,2.8817) (2.8500,2.8795) (2.8875,2.8778)
(2.9250,2.8766) (2.9625,2.8759) (3.0000,2.8756) (3.0375,2.8759) (3.0750,2.8766) (3.1125,2.8778)
(3.1500,2.8795) (3.1875,2.8817) (3.2250,2.8842) (3.2625,2.8872) (3.3000,2.8906) (3.3375,2.8942)
(3.3750,2.8981) (3.4125,2.9021) (3.4500,2.9061) (3.4875,2.9100) (3.5250,2.9134) (3.5625,2.9162)
(3.6000,2.9180) (3.6375,2.9185) (3.6750,2.9170) (3.7125,2.9130) (3.7500,2.9059) (3.7875,2.8946)
(3.8250,2.8783) (3.8625,2.8558) (3.9000,2.8256) (3.9375,2.7863) (3.9750,2.7361) (4.0125,2.6730)
(4.0500,2.5948) (4.0875,2.4991) (4.1250,2.3833) (4.1625,2.2450) (4.2000,2.0821) (4.2375,1.8935)
(4.2750,1.6798) (4.3125,1.4449) (4.3500,1.1965) (4.3875,0.9465) (4.4250,0.7097) (4.4625,0.5009)
(4.5000,0.3309) (4.5375,0.2039) (4.5750,0.1170) (4.6125,0.0625) (4.6500,0.0311) (4.6875,0.0145)
(4.7250,0.0063) (4.7625,0.0026) (4.8000,0.0010) (4.8375,0.0004) (4.8750,0.0001) (4.9125,0.0000)
(4.9500,0.0000) (4.9875,0.0000) (5.0250,0.0000) (5.0625,0.0000) (5.1000,0.0000) (5.1375,0.0000)
(5.1750,0.0000) (5.2125,0.0000) (5.2500,0.0000) (5.2875,0.0000) (5.3250,0.0000) (5.3625,0.0000)
(5.4000,0.0000) (5.4375,0.0000) (5.4750,0.0000) (5.5125,0.0000) (5.5500,0.0000) (5.5875,0.0000)
(5.6250,0.0000) (5.6625,0.0000) (5.7000,0.0000) (5.7375,0.0000) (5.7750,0.0000) (5.8125,0.0000)
(5.8500,0.0000) (5.8875,0.0000) (5.9250,0.0000) (5.9625,0.0000) (6.0000,0.0000)
};
\end{scope}
\draw[very thick,brown!80!black,dashed] (0.7,-.95)--(1.55,-.95) node[right,black] {Equilibrium $\rho$};
\draw[very thick,blue!80!black] (5.25,-.95)--(6.1,-.95) node[right,black] {Density $P_1$};
\draw[very thick,magenta!85!black] (9.95,-.95)--(10.8,-.95) node[right,black] {Spin $P_r$};
\end{tikzpicture}
\end{center}

To compare the widths, put $\sigma(P)=(\int x^2P(x)\,dx)^{1/2}$. The following values are for the sodium coupling. We use $R$ as the unit of length at each density.

\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$\lambda$ & $\sigma(\rho)$ & $\sigma(P_1)$ & $\sigma(P_r)$ & $m_1$ & $m_r$ & $m_r/m_1$\\
\midrule
$1$ & $0.67625$ & $0.72966$ & $0.67859$ & $0.39445$ & $0.41234$ & $1.04537$\\
$4$ & $0.51650$ & $0.61207$ & $0.52307$ & $0.47400$ & $0.52790$ & $1.11371$\\
$15.791$ & $0.46351$ & $0.58421$ & $0.48315$ & $0.49493$ & $0.56930$ & $1.15027$\\
$100$ & $0.44917$ & $0.57809$ & $0.51224$ & $0.49944$ & $0.55212$ & $1.10547$\\
$200$ & $0.44807$ & $0.57766$ & $0.52737$ & $0.49976$ & $0.54081$ & $1.08214$\\
\bottomrule
\end{tabular}
\end{center}

At $\lambda=4$ the spin disturbance still follows the cloud closely, while the density disturbance gives more weight to the outer layers. At $\lambda=100$ the cloud is almost parabolic. The spin profile has broadened and the 2 averages are closer. This explains how the speed ratio can fall even as the envelope keeps rising in the plot of Section 10.

\section{Critical exponents}

We now vary $p$, keeping $r=r_{\rm Na}$ in the column $Q_p$.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $\lambda$ & $C_p$ & $A_p$ & $Q_p$ & $T_p'$\\
\midrule
$7$ & $21.4$ & $1.066667$ & $1.066663$ & $1.059276$ & $-0.0000011$\\
$8$ & $15$   & $1.058824$ & $1.061248$ & $1.055562$ & $0.0007535$\\
$9$ & $10.5$ & $1.052632$ & $1.057292$ & $1.052781$ & $0.0015864$\\
$13$ & $8$   & $1.037037$ & $1.049456$ & $1.046054$ & $0.0049429$\\
\bottomrule
\end{tabular}
\end{center}

At $p=8$ the envelope is already above $C_p$ at the indicated density, while sodium is below it. At $p=9$ the sodium excess is small. A more pronounced example is
\[
 Q_{13}(8,r_{\rm Na})\simeq 1.046053762,\qquad C_{13}=\frac{28}{27}\simeq1.037037037.
\]
Theorem~\ref{box} proves eventual failure. The exponents in the table are numerical examples.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[xshift=0cm]
\draw[gray!20] (0.0000,3.5200)--(0.0000,0.0000) node[below,black] {$5$};
\draw[gray!20] (1.8212,3.5200)--(1.8212,0.0000) node[below,black] {$10$};
\draw[gray!20] (3.6425,3.5200)--(3.6425,0.0000) node[below,black] {$20$};
\draw[gray!20] (4.7078,3.5200)--(4.7078,0.0000) node[below,black] {$30$};
\draw[gray!20] (6.0500,3.5200)--(6.0500,0.0000) node[below,black] {$50$};
\draw[gray!20] (6.0500,0.3900)--(0.0000,0.3900) node[left,black] {$-10$};
\draw[gray!20] (6.0500,1.0400)--(0.0000,1.0400) node[left,black] {$-5$};
\draw[gray!85,dashed] (6.0500,1.6900)--(0.0000,1.6900) node[left,black] {$0$};
\draw[gray!20] (6.0500,2.3400)--(0.0000,2.3400) node[left,black] {$5$};
\draw[gray!20] (6.0500,2.9900)--(0.0000,2.9900) node[left,black] {$10$};
\draw[->] (0,0)--(6.42,0) node[right] {$\lambda$};
\draw[->] (0,0)--(0,3.72);
\node at (3.025,3.86) {$10^3(A_p-C_p)$};
\draw[black,very thick,line join=round] plot coordinates {
(0.0000,0.5108) (0.1251,0.6108) (0.2959,0.7396) (0.4668,0.8590) (0.6376,0.9691) (0.8084,1.0697)
(0.9793,1.1611) (1.1501,1.2433) (1.2349,1.2808) (1.3210,1.3167) (1.4918,1.3816) (1.6627,1.4385)
(1.8212,1.4846) (1.8335,1.4879) (1.9494,1.5173) (2.0044,1.5302) (2.1752,1.5662) (2.3461,1.5962)
(2.5169,1.6209) (2.6878,1.6408) (2.8586,1.6566) (2.8866,1.6588) (3.0216,1.6681) (3.0295,1.6686)
(3.2003,1.6775) (3.3711,1.6836) (3.5420,1.6873) (3.6425,1.6886) (3.7128,1.6892) (3.8202,1.6895)
(3.8837,1.6894) (4.0545,1.6883) (4.2254,1.6862) (4.3962,1.6834) (4.5671,1.6799) (4.7379,1.6761)
(4.9088,1.6720) (5.0796,1.6678) (5.2505,1.6635) (5.4213,1.6594) (5.5921,1.6553) (5.7630,1.6515)
(5.9338,1.6479) (6.0500,1.6456)
};
\draw[blue!80!black,dashed,very thick,line join=round] plot coordinates {
(0.0000,1.0863) (0.1251,1.1763) (0.2959,1.2914) (0.4668,1.3971) (0.6376,1.4935) (0.8084,1.5804)
(0.9793,1.6580) (1.1501,1.7265) (1.2349,1.7572) (1.3210,1.7862) (1.4918,1.8375) (1.6627,1.8808)
(1.8212,1.9142) (1.8335,1.9165) (1.9494,1.9368) (2.0044,1.9453) (2.1752,1.9677) (2.3461,1.9843)
(2.5169,1.9957) (2.6878,2.0024) (2.8586,2.0050) (2.8866,2.0051) (3.0216,2.0042) (3.0295,2.0041)
(3.2003,2.0002) (3.3711,1.9936) (3.5420,1.9849) (3.6425,1.9790) (3.7128,1.9746) (3.8202,1.9673)
(3.8837,1.9628) (4.0545,1.9500) (4.2254,1.9364) (4.3962,1.9223) (4.5671,1.9080) (4.7379,1.8935)
(4.9088,1.8791) (5.0796,1.8649) (5.2505,1.8510) (5.4213,1.8374) (5.5921,1.8244) (5.7630,1.8118)
(5.9338,1.7998) (6.0500,1.7920)
};
\draw[brown!85!black,very thick,line join=round] plot coordinates {
(0.0000,1.5619) (0.1251,1.6446) (0.2959,1.7496) (0.4668,1.8453) (0.6376,1.9316) (0.8084,2.0083)
(0.9793,2.0758) (1.1501,2.1340) (1.2349,2.1597) (1.3210,2.1835) (1.4918,2.2244) (1.6627,2.2573)
(1.8212,2.2811) (1.8335,2.2827) (1.9494,2.2959) (2.0044,2.3011) (2.1752,2.3131) (2.3461,2.3192)
(2.5169,2.3202) (2.6878,2.3165) (2.8586,2.3087) (2.8866,2.3071) (3.0216,2.2981) (3.0295,2.2975)
(3.2003,2.2833) (3.3711,2.2666) (3.5420,2.2478) (3.6425,2.2361) (3.7128,2.2275) (3.8202,2.2141)
(3.8837,2.2059) (4.0545,2.1835) (4.2254,2.1604) (4.3962,2.1371) (4.5671,2.1136) (4.7379,2.0902)
(4.9088,2.0671) (5.0796,2.0444) (5.2505,2.0223) (5.4213,2.0007) (5.5921,1.9799) (5.7630,1.9599)
(5.9338,1.9406) (6.0500,1.9280)
};
\draw[magenta!80!black,very thick,line join=round] plot coordinates {
(0.0000,2.8626) (0.1251,2.9301) (0.2959,3.0142) (0.4668,3.0887) (0.6376,3.1536) (0.8084,3.2087)
(0.9793,3.2541) (1.1501,3.2901) (1.2349,3.3045) (1.3210,3.3168) (1.4918,3.3348) (1.6627,3.3443)
(1.8212,3.3460) (1.8335,3.3459) (1.9494,3.3427) (2.0044,3.3401) (2.1752,3.3276) (2.3461,3.3089)
(2.5169,3.2847) (2.6878,3.2556) (2.8586,3.2222) (2.8866,3.2164) (3.0216,3.1869) (3.0295,3.1852)
(3.2003,3.1450) (3.3711,3.1023) (3.5420,3.0576) (3.6425,3.0305) (3.7128,3.0113) (3.8202,2.9815)
(3.8837,2.9638) (4.0545,2.9156) (4.2254,2.8670) (4.3962,2.8183) (4.5671,2.7699) (4.7379,2.7218)
(4.9088,2.6744) (5.0796,2.6278) (5.2505,2.5822) (5.4213,2.5378) (5.5921,2.4945) (5.7630,2.4525)
(5.9338,2.4118) (6.0500,2.3850)
};
\end{scope}
\begin{scope}[xshift=7.75cm]
\draw[gray!20] (0.0000,3.5200)--(0.0000,0.0000) node[below,black] {$5$};
\draw[gray!20] (1.8212,3.5200)--(1.8212,0.0000) node[below,black] {$10$};
\draw[gray!20] (3.6425,3.5200)--(3.6425,0.0000) node[below,black] {$20$};
\draw[gray!20] (4.7078,3.5200)--(4.7078,0.0000) node[below,black] {$30$};
\draw[gray!20] (6.0500,3.5200)--(6.0500,0.0000) node[below,black] {$50$};
\draw[gray!20] (6.0500,0.3900)--(0.0000,0.3900) node[left,black] {$-10$};
\draw[gray!20] (6.0500,1.0400)--(0.0000,1.0400) node[left,black] {$-5$};
\draw[gray!85,dashed] (6.0500,1.6900)--(0.0000,1.6900) node[left,black] {$0$};
\draw[gray!20] (6.0500,2.3400)--(0.0000,2.3400) node[left,black] {$5$};
\draw[gray!20] (6.0500,2.9900)--(0.0000,2.9900) node[left,black] {$10$};
\draw[->] (0,0)--(6.42,0) node[right] {$\lambda$};
\draw[->] (0,0)--(0,3.72);
\node at (3.025,3.86) {$10^3(Q_p-C_p)$};
\draw[black,very thick,line join=round] plot coordinates {
(0.0000,0.0631) (0.1251,0.1491) (0.2959,0.2585) (0.4668,0.3581) (0.6376,0.4481) (0.8084,0.5282)
(0.9793,0.5988) (1.1501,0.6598) (1.2349,0.6867) (1.3210,0.7118) (1.4918,0.7550) (1.6627,0.7898)
(1.8212,0.8152) (1.8335,0.8168) (1.9494,0.8310) (2.0044,0.8365) (2.1752,0.8494) (2.3461,0.8560)
(2.5169,0.8569) (2.6878,0.8527) (2.8586,0.8439) (2.8866,0.8420) (3.0216,0.8315) (3.0295,0.8309)
(3.2003,0.8142) (3.3711,0.7943) (3.5420,0.7715) (3.6425,0.7569) (3.7128,0.7462) (3.8202,0.7292)
(3.8837,0.7187) (4.0545,0.6893) (4.2254,0.6582) (4.3962,0.6257) (4.5671,0.5918) (4.7379,0.5569)
(4.9088,0.5209) (5.0796,0.4839) (5.2505,0.4462) (5.4213,0.4077) (5.5921,0.3685) (5.7630,0.3286)
(5.9338,0.2880) (6.0500,0.2601)
};
\draw[blue!80!black,dashed,very thick,line join=round] plot coordinates {
(0.0000,0.6691) (0.1251,0.7465) (0.2959,0.8440) (0.4668,0.9320) (0.6376,1.0103) (0.8084,1.0790)
(0.9793,1.1381) (1.1501,1.1879) (1.2349,1.2093) (1.3210,1.2287) (1.4918,1.2609) (1.6627,1.2850)
(1.8212,1.3004) (1.8335,1.3013) (1.9494,1.3083) (2.0044,1.3106) (2.1752,1.3132) (2.3461,1.3098)
(2.5169,1.3010) (2.6878,1.2873) (2.8586,1.2693) (2.8866,1.2660) (3.0216,1.2486) (3.0295,1.2475)
(3.2003,1.2223) (3.3711,1.1943) (3.5420,1.1639) (3.6425,1.1450) (3.7128,1.1313) (3.8202,1.1100)
(3.8837,1.0970) (4.0545,1.0613) (4.2254,1.0244) (4.3962,0.9866) (4.5671,0.9479) (4.7379,0.9087)
(4.9088,0.8690) (5.0796,0.8290) (5.2505,0.7887) (5.4213,0.7483) (5.5921,0.7077) (5.7630,0.6670)
(5.9338,0.6262) (6.0500,0.5985)
};
\draw[brown!85!black,very thick,line join=round] plot coordinates {
(0.0000,1.1672) (0.1251,1.2382) (0.2959,1.3270) (0.4668,1.4063) (0.6376,1.4760) (0.8084,1.5361)
(0.9793,1.5867) (1.1501,1.6280) (1.2349,1.6452) (1.3210,1.6604) (1.4918,1.6842) (1.6627,1.6999)
(1.8212,1.7076) (1.8335,1.7079) (1.9494,1.7094) (2.0044,1.7089) (2.1752,1.7035) (2.3461,1.6921)
(2.5169,1.6754) (2.6878,1.6540) (2.8586,1.6284) (2.8866,1.6238) (3.0216,1.6006) (3.0295,1.5992)
(3.2003,1.5669) (3.3711,1.5319) (3.5420,1.4947) (3.6425,1.4720) (3.7128,1.4558) (3.8202,1.4305)
(3.8837,1.4153) (4.0545,1.3738) (4.2254,1.3314) (4.3962,1.2884) (4.5671,1.2450) (4.7379,1.2014)
(4.9088,1.1577) (5.0796,1.1140) (5.2505,1.0705) (5.4213,1.0273) (5.5921,0.9843) (5.7630,0.9417)
(5.9338,0.8995) (6.0500,0.8709)
};
\draw[magenta!80!black,very thick,line join=round] plot coordinates {
(0.0000,2.5172) (0.1251,2.5749) (0.2959,2.6457) (0.4668,2.7068) (0.6376,2.7581) (0.8084,2.7998)
(0.9793,2.8318) (1.1501,2.8544) (1.2349,2.8622) (1.3210,2.8678) (1.4918,2.8725) (1.6627,2.8689)
(1.8212,2.8586) (1.8335,2.8576) (1.9494,2.8457) (2.0044,2.8390) (2.1752,2.8138) (2.3461,2.7826)
(2.5169,2.7460) (2.6878,2.7047) (2.8586,2.6592) (2.8866,2.6514) (3.0216,2.6126) (3.0295,2.6103)
(3.2003,2.5583) (3.3711,2.5040) (3.5420,2.4478) (3.6425,2.4140) (3.7128,2.3901) (3.8202,2.3532)
(3.8837,2.3313) (4.0545,2.2719) (4.2254,2.2122) (4.3962,2.1525) (4.5671,2.0930) (4.7379,2.0340)
(4.9088,1.9757) (5.0796,1.9182) (5.2505,1.8617) (5.4213,1.8063) (5.5921,1.7520) (5.7630,1.6990)
(5.9338,1.6473) (6.0500,1.6129)
};
\end{scope}
\draw[very thick,black] (1.7000,-0.8800)--(2.4000,-0.8800) node[right,black] {$p=7$};
\draw[very thick,blue!80!black,dashed] (4.6000,-0.8800)--(5.3000,-0.8800) node[right,black] {$p=8$};
\draw[very thick,brown!85!black] (7.5000,-0.8800)--(8.2000,-0.8800) node[right,black] {$p=9$};
\draw[very thick,magenta!80!black] (10.4000,-0.8800)--(11.1000,-0.8800) node[right,black] {$p=13$};
\end{tikzpicture}

\small Excess over the Thomas-Fermi factor, multiplied by $1000$.\\
Left, the envelope over all mixtures. Right, sodium. Both horizontal axes are logarithmic.
\end{center}

\subsection*{Computation}

We use second differences on $[0,L_0]$, with even reflection at $0$, a Dirichlet condition at $L_0$ and the doubled trapezoidal rule. Newton iteration solves the stationary equation and the normalization simultaneously. We check the sign, norm and equation residual of the computed profile. For $s=1,r$ solve the tridiagonal systems
\[
 K_s x_s=u,\qquad J_s=\langle u,x_s\rangle.
\]
The quantities entering the tables are $Q_p=J_1/(rJ_r)$, $\mu'=1/(2\lambda J_1)$ and $A_p=I/\mu'$. Differentiating the discrete equations at fixed $s$ gives
\[
 \dot u=\frac{x_1/J_1-u}{2\lambda},\qquad
 \dot J_s=2\langle \dot u,x_s\rangle-
 \int \big((1+2s)(u^2+2\lambda u\dot u)-\mu'\big)x_s^2,
\]
where the dots denote $\lambda$ derivatives and the integral denotes the corresponding quadrature. We differentiate the kinetic energy of the mesh directly as a separate check on the virial identity.

The candidate contact equations are
\[
 D(p,\lambda)=0,\qquad \lambda\partial_\lambda D(p,\lambda)=0,
 \qquad D=A_p-C_p\quad\text{or}\quad D=Q_p(\lambda,r_{\rm Na})-C_p.
\]
We solve near $(7,21)$ and $(9,10)$, respectively. Write $p_*,\lambda_*$ for the first pair and $p_{\rm Na},\lambda_{\rm Na}$ for the second. In the harmonic case we solve for the stationary point $\lambda_{\rm peak}$ in $[10,25]$.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
Mesh & $\lambda_{\rm peak}$ & $p_*$ & $\lambda_*$ & $p_{\rm Na}$ & $\lambda_{\rm Na}$\\
\midrule
$1/100$ & $15.791094$ & $7.002093$ & $21.404522$ & $8.948150$ & $10.516636$\\
$1/200$ & $15.791179$ & $7.001870$ & $21.406140$ & $8.947894$ & $10.517211$\\
$1/400$ & $15.791201$ & $7.001814$ & $21.406544$ & $8.947830$ & $10.517355$\\
$1/800$ & $15.791206$ & $7.001800$ & $21.406645$ & $8.947814$ & $10.517391$\\
$1/1600$ & $15.791207$ & $7.001796$ & $21.406671$ & $8.947810$ & $10.517400$\\
\midrule
Extrapolated & $15.791208$ & $7.001795$ & $21.406679$ & $8.947809$ & $10.517403$\\
\bottomrule
\end{tabular}
\end{center}

Here $L_0=16$ in the harmonic case and $4$ near the 2 contacts. Increasing these endpoints to $20$ and $5$ at mesh $1/400$ changes each entry by less than $2\cdot10^{-9}$. The last row uses $(4X_{1/1600}-X_{1/800})/3$. The plots use mesh $1/400$. For the harmonic speeds and the table of steep traps we use $1/800$.

For an independent check at $(13,8)$ we solve for $u,x_1,x_r$ and the accumulated norm and scalar products by adaptive collocation on $[0,3]$. At tolerance $10^{-8}$ this gives $1.04605376213$, agreeing with the extrapolated difference scheme within $10^{-9}$. A separate Fourier calculation on $[-4,4]$ with $384$ grid points gives $1.0460537621$ at the same point and $A_7(21.4)-C_7\simeq-4.08\cdot10^{-6}$. The companion code includes all 3 methods. These checks measure numerical consistency and give no rigorous enclosure of the continuum answers.

\subsection*{A threshold in the interaction ratio}

For a fixed trap we can characterize the mixtures that ever exceed $C_p$.

\begin{prop}\label{crit}
For each $p>0$ there is $r_*(p)\in[0,1)$ such that
\[
 \max_{\lambda>0} Q_p(\lambda,r)>C_p
 \quad\Longleftrightarrow\quad 0<r<r_*(p)
\]
for $0<r<1$. We have $r_*(p)=0$ exactly when $B_p=C_p$, and $r_*(p)\to1$ as $p\to\infty$.
\end{prop}

\begin{proof}
Put $G_p(r)=\max_{\lambda>0}Q_p(\lambda,r)$. By Theorem~\ref{env} this is a finite convex function of $r$, being the supremum of convex functions. In fact it is strictly convex, by taking a maximizer at an interior point of any chord and using strict convexity at that density. In particular it is continuous on $(0,1)$. By Corollary~\ref{max} it decreases strictly from $B_p$ to $1$, with $B_p\geq C_p>1$. If $B_p>C_p$ take the unique root of $G_p(r)=C_p$. Otherwise take $r_*(p)=0$. Finally every fixed $r<1$ in the open interval lies below $r_*(p)$ for all sufficiently large $p$ by Theorem~\ref{box}.
\end{proof}

At a positive threshold there is a finite maximizing density. At this density we have both $Q_p=C_p$ and $\partial_\lambda Q_p=0$. Thus the second contact system is necessary. A solution could also represent a secondary local maximum at the given $p$ and $r$.

There is also a quantitative restriction. When $B_p>C_p$, apply the strict chord bound of Theorem~\ref{env} at a maximizing density for $r_*(p)$. It gives
\[
 C_p<r_*(p)+(1-r_*(p))B_p,\qquad
 r_*(p)<\frac{B_p-C_p}{B_p-1}.
\]
Thus a small excess of the envelope can leave a whole interval of coupling ratios below the Thomas-Fermi factor at every density.

\subsection*{Questions suggested by the computations}

For a harmonic trap Theorem~\ref{six} gives $B_2=6/5$ and hence $r_*(2)=0$. Corollary~\ref{max} shows that $M_2(r)/\sqrt r$ decreases strictly from $\sqrt{6/5}$ to $1$. The shape of the curve at fixed $r$ remains to be determined.

\begin{conjecture}\label{harm}
For $p=2$ and $0<r<1$, the function $\lambda\to Q_2(\lambda,r)$ increases strictly up to a single maximum and then decreases strictly.
\end{conjecture}

For the envelope one can ask how the sign of the kinetic energy derivative changes as the walls become steeper.

\begin{conjecture}\label{transition}
There is a critical exponent $p_*>0$ with the following properties. For $0<p<p_*$ one has $T_p'<0$ everywhere. At $p=p_*$ the derivative has a single double zero and is negative elsewhere. For $p>p_*$ the derivative has exactly $2$ simple zeros, and is positive precisely between them.
\end{conjecture}

At a zero of $T_p'$ the derivative of $A_p-C_p$ vanishes exactly when $T_p''=0$, by Theorem~\ref{vir}. This explains the first pair of numerical equations. The value $7.001795$ is close enough to $7$ to make the distinction worth checking by rigorous bounds.

\begin{question}
For fixed $0<r<1$, let
\[
 \mathcal P(r)=\{p>0:\ Q_p(\lambda,r)>C_p
                         \text{ for some }\lambda>0\}.
\]
Is this set a half-line $(p_c(r),\infty)$, with $p_c(r)$ strictly increasing in $r$?
\end{question}

For each fixed $r$, Theorem~\ref{box} gives a half-line contained in $\mathcal P(r)$. Theorem~\ref{env} gives $\mathcal P(r_2)\subset\mathcal P(r_1)$ if $r_1<r_2$. Neither result excludes further components. For sodium the local contact suggests $p_c(r_{\rm Na})\simeq8.9478$.

\subsection*{Where is the maximizing density?}

When the spin coupling tends to zero, the height of the envelope can force the maximizing density to stay in a compact interval.

\begin{prop}
Suppose $B_p>C_p$. Then $S_p=\{\lambda>0:A_p(\lambda)=B_p\}$ is a nonempty compact set. For any choice of maximizing densities $\lambda_r$ of $Q_p(\cdot,r)$, the distance from $\lambda_r$ to $S_p$ tends to zero as $r\downarrow0$. Moreover
\[
 \frac{M_p(r)^2}{r}=B_p-d_p r+o(r),\qquad
 d_p=\min_{\lambda\in S_p}\big(-\partial_r Q_p(\lambda,0)\big)>0
\]
with the derivative taken from the right.
\end{prop}

\begin{proof}
The limits of $A_p$ are $1$ and $C_p$, both below $B_p$. Since
\[
 B_p\geq A_p(\lambda_r)\geq Q_p(\lambda_r,r)\longrightarrow B_p,
\]
compactness gives the first assertions. The resolvent formula in Theorem~\ref{env} gives a continuous strictly negative derivative at $r=0$ and a uniform first order expansion on compact density intervals. Indeed the gap of $L$ on $u^\perp$ stays positive there by continuity and simplicity. Test at a point of $S_p$ realizing $d_p$ for the lower bound. For the upper bound expand at $\lambda_r$, using $A_p(\lambda_r)\leq B_p$ and $-\partial_r Q_p(\lambda_r,0)\geq d_p-o(1)$.
\end{proof}

In the harmonic trap $B_2=C_2$ and the supremum of $A_2$ is approached only at infinity. Theorem~\ref{peak} gives the contrasting laws
\[
 \lambda_r\sim\frac23\left(\frac{175\log(1/r)}{8r}\right)^{3/8},\qquad
 \frac65-\frac{M_2(r)^2}{r}\sim 2\sqrt{\frac{8r\log(1/r)}{4375}}.
\]
Thus the location of the supremum of the envelope has consequences even for mixtures with strictly positive spin coupling.

\end{document}